\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}.}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\EE}{\mathcal E}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\one}{\mathbf 1}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dv}{\,d\mathrm{vol}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks[2]
\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\hypersetup{pdftitle={A non-instanton of unit charge on the round four-sphere},
  pdfauthor={Xueyuan Wan}}
\title[A non-instanton of unit charge]{A non-instanton of unit charge on the round four-sphere}
\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}

\date{December 15, 2026}

\begin{document}
\begin{abstract}
We prove that the $\mathrm{SU}(2)$ bundle of second Chern number
one on the round four-sphere carries a smooth Yang--Mills connection
that is neither self-dual nor anti-self-dual. Its energy is less than
twenty-three times that of the basic instanton. We construct the initial
connection explicitly and let it evolve under the Yang--Mills flow.
When curvature concentrates, we track the charge using the action of
a finite group on the Dirac kernels.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $E$ be a complex vector bundle of rank two over the unit round
sphere $S^4$ with structure group $\SU(2)$, the group of unitary
$2\times2$ matrices of determinant one. Let $A$ be a connection on
$E$ and $F_A$ its curvature. The Yang--Mills equation for $A$ is
\[
                         d_A^*F_A=0,
\]
where $d_A^*$ is the formal adjoint of the exterior covariant
derivative $d_A$. Let $*$ denote the Hodge operator. By the Bianchi
identity $d_AF_A=0$, each of the first-order equations
\[
                  *F_A=F_A, \qquad *F_A=-F_A
\]
implies the Yang--Mills equation. We call a solution of either
first-order equation an \emph{instanton}. When necessary, we specify
whether it is self-dual or anti-self-dual.

The simplest nonflat example is the basic instanton of
Belavin, Polyakov, Schwartz and Tyupkin \cite{BPST}. The second
Chern number of the underlying bundle has absolute value one.
Does this bundle carry a Yang--Mills connection whose energy
exceeds that of the basic instanton? Sadun and Segert's
quadrupole construction gives such connections for every other
absolute value of the second Chern number \cite[pp.~363--365]{SS92}.
Our aim is to settle the remaining case.

\begin{theorem}\label{thm:main}
On the round four-sphere, the $\SU(2)$ bundle with second Chern
number one admits a smooth Yang--Mills connection $A$ whose curvature
has a nonzero self-dual part $F_A^+$ and a nonzero anti-self-dual
part $F_A^-$.
The energy of $A$ is strictly less than $23$ times the energy of the
basic instanton.
\end{theorem}

Here $F_A^\pm=(F_A\pm *F_A)/2$. The assertion is that neither
$F_A^+$ nor $F_A^-$ vanishes identically. An orientation-reversing
isometry gives the same conclusion for second Chern number $-1$.
Trivializing the bundle over each hemisphere gives a transition
function $S^3\to\SU(2)\simeq S^3$ on the equator. Its degree is
the second Chern number up to a common sign. Since this degree
determines the bundle up to isomorphism, the assertion concerns
a prescribed bundle.

\subsection{The existence question}
On $S^4$, the instantons classified by Atiyah, Drinfeld, Hitchin
and Manin \cite{ADHM} are the absolute minima of the energy.
A Yang--Mills connection is weakly stable if the second variation
of the energy is nonnegative. Bourguignon, Lawson and Simons
\cite[Theorem~4.1]{BLS} proved that every weakly stable $\SU(2)$
Yang--Mills connection on $S^4$ is an instanton. This result was
developed further in \cite{BL}. For a recent result on weakly
stable irreducible fields with more general structure groups, see
Ge and Xiao \cite[Theorem~1.3]{GX}. In his 1982 problem list,
Yau \cite[Problem~117]{Yau} asked whether duality holds without
assuming stability. By \cite[Theorem~4.1]{BLS}, every connection
as in Theorem~\ref{thm:main} is unstable.

In 1989, Sibner, Sibner and Uhlenbeck \cite{SSU} constructed
nonminimal solutions on the trivial bundle by a minimax argument.
Sadun and Segert announced their quadrupole construction in
\cite[Theorem~1 and Corollary~2]{SS91} and gave the proof in
\cite[Theorem~1.1]{SS92}. Bor obtained related existence results
by invariant minimization \cite[Theorems~2.1 and~3.1]{Bor}.

The existence argument for the quadrupole action does not cover
bundles with Chern number $\pm1$. To see why, identify $S^4$ with
the unit sphere in the space of real traceless symmetric $3\times3$
matrices. Rotations act on these matrices by conjugation.
The orbit space is an interval whose endpoints correspond to the
two orbits of matrices with a repeated eigenvalue. On each of these
orbits, the identity component of the stabilizer is a circle.
For the lifted $\SU(2)$ action, let $n_+$ and $n_-$ denote the
positive odd weights of these circles on the corresponding fibers.
By \cite[Proposition~1.5]{Bor}, the absolute value of the Chern
number is
\[
                       \frac{|n_+^2-n_-^2|}{8}.
\]
If this value is $1$, then $|n_+-n_-|(n_++n_-)=8$.
Both factors are even, and the first is smaller than the second,
so they must be $2$ and $4$, respectively. The weights are therefore
$3$ and $1$, but the existence argument requires both weights to
exceed $1$.

Bor asked whether nonminimal solutions exist for Chern numbers
$1$ and $-1$ \cite[p.~405, Remark~3]{Bor}. Parker also stated the
existence result for the other bundles in \cite[Corollary~5.2]{Parker}.
R{\aa}de discusses a gap in Parker's compactness argument and treats
the quadrupole action in \cite[pp.~3--5, Example~2]{Rade}.
In their later account \cite{SS93}, Sadun and Segert explicitly
left open the case of Chern number $\pm1$.

Sadun and Segert \cite{Stat} used numerical methods to study the
ordinary differential equations for their invariant solutions.
Radu and Tchrakian \cite{RT} used a different numerical approach
based on two commuting rotations. In their notation, the choice
$m=3$ and $n_1=n_2=1$ gives unit charge. For $n_1=n_2=1$, they
report larger numerical errors and leave the existence question
for further study.

For Chern number zero, the result below follows from \cite{SSU},
and for absolute Chern number at least two, from
\cite[pp.~364--365]{SS92}. Theorem~\ref{thm:main} and an
orientation-reversing isometry give the two remaining cases.
\begin{corollary}\label{cor:all}
Every principal $\SU(2)$ bundle over the round four-sphere carries
a smooth Yang--Mills connection which is neither self-dual nor
anti-self-dual.
\end{corollary}

\subsection{Normalization and energy gaps}
We identify $\SU(2)$ with the unit quaternions $\Sp(1)$ and $E$
with a right quaternionic line. For $b$ in the Lie algebra of imaginary
quaternions, we set $|b|^2=-\tr_{\C}(b^2)/2$. In an orthonormal
frame $(e_i)$, the squared norm of a two-form $\omega$ is
$|\omega|^2=\sum_{i<j}|\omega(e_i,e_j)|^2$. We define the energy
$\EE$ and the charge $k$ by
\begin{equation}\label{eq:energy}
 \EE_\pm(A)=\frac1{4\pi^2}\int_{S^4}|F_A^\pm|^2\dv,\qquad
 \EE=\EE_++\EE_-,\qquad k=\EE_+-\EE_- .
\end{equation}
With the inner product $-\tr_{\C}(bc)$ and a factor of $1/2$ in the
functional, the energy is $4\pi^2\EE$. The Chern--Weil formula gives
\[
 k=-\frac1{8\pi^2}\int_{S^4}\tr_{\C}(F_A\wedge F_A)
   =-\langle c_2(E),[S^4]\rangle .
\]
The definitions of $\EE$ and $k$ give
\begin{equation}\label{eq:split}
       \EE=|k|+2\min(\EE_+,\EE_-).
\end{equation}
A reflection interchanges $\EE_+$ and $\EE_-$, so it preserves
$\EE$ and changes the sign of $k$. Thus it suffices throughout to
obtain $|k|=1$.

Min-Oo proved $L^2$ isolation theorems for Yang--Mills connections
in \cite{MO} and in joint work with Dodziuk \cite{DM}. Gursky,
Kelleher and Streets \cite[Corollary~1.2]{GKS} later obtained a sharp
conformal estimate. By the parabolic theorem of Dayaprema and
Waldron \cite[Theorem~1.1]{DW}, the Yang--Mills flow on the round
sphere gives a deformation retraction of the sublevel set
$\EE<|k|+2$ onto the instantons. The flow fixes every Yang--Mills
connection, so every such connection in this sublevel set is an
instanton. Thus a non-instanton of unit charge must have $\EE\ge3$.
Waldron and Yin \cite[Corollary~1.3]{WY} obtain a strict gap
above $3$.

Our existence proof is independent of these lower bounds. The upper
bound $23$ is the sum of the energies of the three instantons in
our construction. We do not claim that this bound is optimal.

\subsection{Idea of the proof}
We start with an anti-self-dual connection of charge $-11$ and
insert a self-dual connection of charge $6$ at each of two antipodal
points. The resulting connection has charge $-11+6+6=1$.
At each point the fibers must be identified equivariantly. We shall
show that with these identifications the energy is
\[
                        23-6\eta^2+o(\eta^2)
\]
as the insertion scale $\eta$ tends to zero. Since the leading
correction is negative, the energy is less than $23$ for all
sufficiently small $\eta>0$. We fix one such connection and
use it as initial data for the ordinary Yang--Mills flow.

In the quadrupole action, even the smallest orbits have positive
dimension. Our group is the product of the symmetric group on
five letters and a group of order two. Since this group is finite,
curvature can concentrate on a whole orbit. To study the possible
losses of charge, we regard the two kernels of the twisted Dirac
operator as representations of the group. For our initial bundle,
their formal difference is $L-Y$, where $L$ and $Y$ are distinct
irreducible representations of dimensions six and five, respectively.
The dimension of $L-Y$ gives only the charge.

Suppose, for example, that the local index has dimension one at each
of the ten vertices of the orbit described in Section~\ref{sec:loss}
and vanishes elsewhere. Then the limiting connection has charge
$-9$ and energy less than $13$. The index shows that its positive
Dirac kernel still contains $L$. A single zero mode would give only
$\EE_+\ge1$ and hence $\EE\ge11$, which is compatible with $\EE<13$.

On restriction to the alternating group, $L$ splits into two
irreducible three-dimensional representations. We shall prove that
one such triple of zero modes suffices to give $\EE_+\ge2$. It follows
that $\EE\ge9+2\cdot2=13$, a contradiction. Here we need both the
strict decrease in energy under insertion and the factor of two in
the zero-mode estimate.

We describe the spinors and the group action in Section~\ref{sec:spin}.
In Section~\ref{sec:models} we construct the two instantons.
Section~\ref{sec:insert} shows how to insert two copies of the
self-dual instanton into the anti-self-dual background.
The proof of the curvature estimate in Section~\ref{sec:modes} uses
the finite polynomial computation in Appendix~\ref{sec:cert}.
In Sections~\ref{sec:flow} and~\ref{sec:loss}, we pass to the limit
and determine the possible changes in charge.

\section{Spinors and the group action}\label{sec:spin}

\subsection{The action on the sphere}
Throughout, $\R$, $\C$ and $\HH$ denote the real numbers, the complex
numbers and the quaternions, respectively. We write $S_n$ for the symmetric
group on $n$ letters and $A_n$ for its alternating subgroup.
All representations are real unless otherwise stated. We use $\one$ for
the trivial representation and $+$ for direct sums of representations.
A character preceding a module indicates that we tensor the module
with the corresponding line.

Let $H=\{x\in\mathbb R^5:\sum_i x_i=0\}$ with its Euclidean metric,
and let $G=S_5\times\langle T\rangle$ with $T^2=1$.
Denote by $\epsilon$ the sign character of $S_5$ and by $\delta$ the
character of $G$ that is trivial on $S_5$ and satisfies $\delta(T)=-1$.
For $(x,t)\in X=\delta H\oplus\mathbb R\epsilon$, we have
$T(x,t)=(-x,t)$. Each $\sigma\in S_5$ permutes the coordinates of
$x$ and multiplies $t$ by $\epsilon(\sigma)$. The action of $G$ on $X$
is orthogonal and preserves orientation. We consider its restriction
to the unit sphere $S^4$ in $X$. The point $q=(0,1)$ has stabilizer
$J=G_q=A_5\times\langle T\rangle$.

Define the real $S_5$-modules
\[
 L=\Lambda^2H,\qquad
 Y=\{(y_{ij})_{i<j}:\sum_{j\ne i}y_{ij}=0\ \text{for each }i\},
\]
where we set $y_{ji}=y_{ij}$ for $i<j$. We let $T$ act trivially on
both modules. The dimensions of $L$ and $Y$ are six and five, respectively.
Choose an orientation of $H$ and write $L_\pm$ for the two eigenspaces
of the Hodge star $*$ on $L$. Give $Y$ the squared norm
$\sum_{i<j}y_{ij}^2$. The permutation representation on unordered
pairs decomposes as $\mathbf1+H+Y$.

The incidence map $(a_i)\mapsto(a_i+a_j)_{i<j}$ is injective,
and $Y$ is the orthogonal complement of its image. This proves the
assertion about unordered pairs. The Hodge operator on $H$ changes
sign under an odd permutation. We distinguish the orientation of $H$
used to define this operator from the orientation of the sphere.

\subsection{The spinor lines}
Let $S=\HH^2$ be the spin module of $\Spin(5)$, the double
cover of $\SO(5)$. We use Hermitian Clifford matrices $\Gamma(v)$
with $\Gamma(v)^2=|v|^2$. They satisfy the Clifford relation
\[
  \Gamma(v)\Gamma(w)+\Gamma(w)\Gamma(v)=2(v,w)I.
\]
For a positively oriented orthonormal basis $(e_1,\ldots,e_4)$ of $H$,
we require $\Gamma(e_1)\cdots\Gamma(e_4)=-\Gamma(q)$.
For example, we may take
\[
  \Gamma(e_i)=\begin{pmatrix}0&u_i\\\bar u_i&0\end{pmatrix},
          \qquad (u_1,u_2,u_3,u_4)=(1,\mathbf i,\mathbf j,\mathbf k),
\]
and define $\Gamma(q)$ by the product formula above.
For $p\in S^4$, let $P_\pm(p)=(I\pm\Gamma(p))/2$ be the projections
onto the $\pm1$ eigenlines $S^\pm_p=P_\pm(p)S$ of $\Gamma(p)$.
Projecting the flat connection on $S$ onto $S^\pm$ gives the spin
connections. Indeed, in the homogeneous description
$S^4=\Spin(5)/\Spin(4)$, the infinitesimal rotations that mix $p$
and $p^\perp$ are off diagonal with respect to $S=S^+_p\oplus S^-_p$.
Projection onto either eigenline keeps only the corresponding
diagonal block, which vanishes for these rotations.
We orient $S^4$ so that the projected connection on $S^-$ is
self-dual and has charge $1$.

Let $v,w\in T_pS^4$. Differentiating $P_\pm$ in the curvature formula
$P_\pm dP_\pm\wedge dP_\pm P_\pm$ gives
\begin{equation}\label{eq:spinF}
 F_{S^\pm}(v,w)=\tfrac14[\Gamma(v),\Gamma(w)]\big|_{S^\pm_p}.
\end{equation}
Write $U_\pm=S^\pm_q$. The products $\Gamma(e_1)\Gamma(e_2)$ and
$\Gamma(e_3)\Gamma(e_4)$ agree on $U_+$ and are negatives of each other
on $U_-$. The same relations hold under cyclic permutations of
$e_2,e_3,e_4$. Thus the chosen orientation of $S^4$ at $q$ is opposite
to that of $H$. By homogeneity, $F_{S^-}$ is self-dual and $F_{S^+}$
is anti-self-dual on all of $S^4$. Each curvature has squared norm
$6/4$. Since $\vol(S^4)=8\pi^2/3$, the charges are $1$ for $S^-$
and $-1$ for $S^+$.

Let $\widetilde G$ be the preimage of $G$ in $\Spin(5)$, and use
the same tilde convention for subgroups. We take $\Gamma(q)$
as a lift of $T$. It belongs to $\Spin(5)$ because it is the
negative of a product of four mutually orthogonal unit vectors.
Conjugation by $\Gamma(q)$ changes the sign of each Clifford
matrix of $H$ and fixes $\Gamma(q)$. The lift $\Gamma(q)$ commutes
with $\widetilde A_5$ and acts by $+1$ on $U_+$ and by $-1$ on
$U_-$. A lift of an odd permutation conjugates $\Gamma(q)$ to
$-\Gamma(q)$. We therefore use these two signs on spinors only
over $\widetilde J$. On the real modules of $G$ itself, $T$ is
central.

\subsection{The real index}
Let $E$ be a quaternionic bundle with a unitary action of
$\widetilde G$. Assume that the nonidentity element of the covering
kernel acts on $E$ by $-1$. For an invariant connection $A$ on $E$, set
\begin{equation}\label{eq:dirac}
\begin{aligned}
 D_A^+&:\Gamma(\Hom_{\HH}(S^-,E))\longrightarrow
        \Gamma(\Hom_{\HH}(S^+,E)),\qquad D_A^-=(D_A^+)^*,\\
 R(E)&=[\ker D_A^+]-[\ker D_A^-]\in RO(G).
\end{aligned}
\end{equation}
Here $D_A^+$ and $D_A^-$ are the two parts of the twisted Dirac
operator. We write $\Gamma$ for the space of smooth sections of a
bundle and $\Hom_{\HH}$ for the bundle of right quaternionic linear
maps. The covering kernel acts trivially on $\Hom_{\HH}(S^\pm,E)$
because the two minus signs from $S^\pm$ and $E$ cancel.
Thus $\ker D_A^+$ and $\ker D_A^-$ are real $G$-modules, and their
formal difference $R(E)$ lies in the real representation ring $RO(G)$.
We call a class in $RO(G)$ \emph{genuine} if all its irreducible
multiplicities are nonnegative. The notation $R(E)$ suppresses the
group and the fixed lift. The index is additive. To see that it is
independent of $A$, join any two invariant connections by affine
interpolation. Along this path, the Fredholm index is constant on
each isotypical component.

We check the signs in the twisted Lichnerowicz formula
\cite[(4.4)]{Feehan}. At $p$, choose an orthonormal tangent frame
$(v_i)_{i=1}^4$ and put $\Gamma_i=\Gamma(v_i)$. On spinors, $v_i$
acts by $c_i=\Gamma_i\Gamma(p)$. On homomorphisms, it acts by
precomposition with $c_i^*$. For $i\ne j$, acting on a homomorphism
$h$ first by $v_j$ and then by $v_i$ gives $h\Gamma_i\Gamma_j$.
Evaluated on $(v_i,v_j)$, the curvature of the homomorphism bundle
sends $h$ to $F_A(v_i,v_j)h-h\Gamma_i\Gamma_j/2$.
We square the Dirac operator in a normal frame at $p$.
Since $(\Gamma_i\Gamma_j)^2=-I$ for $i\ne j$, each of the six spin
curvature terms contributes $h/2$, giving $3h$ in all.
In $D_A^\mp D_A^\pm h$, \eqref{eq:spinF} selects the component
$F_A^\pm$ of $F_A$. Thus
\begin{equation}\label{eq:lich}
 D_A^\mp D_A^\pm h=\nabla_A^*\nabla_A h+3h+\mathcal R_\pm h,
 \qquad
 \mathcal R_\pm h=\sum_{i<j} F_A^\pm(v_i,v_j)h\Gamma_i\Gamma_j .
\end{equation}
Here $\nabla_A$ includes the spin connection. In particular,
$R(E)$ is genuine for a self-dual connection, and $-R(E)$ is genuine
for an anti-self-dual connection. A constant bundle with a flat
connection has zero index.

The complex spinor bundles carry invariant symplectic forms, so
complexifying $\Hom_{\HH}(S^\pm,E)$ gives the usual twisted spinor
bundles. Since $TS^4$ is stably trivial, the degree-four term of the
$\widehat A$-class vanishes. The corresponding term in the Chern
character of $E$ is $-c_2(E)$. Applying the twisted index theorem
\cite{AS3} as stated in \cite[Theorem~3.3.4]{Dai}, we obtain
$\dim_{\R}R(E)=k$.
The spin connections also give a direct check on the sign of the
grading. For $E=S^-$, the parallel identity endomorphism spans
$\ker D_A^+$ and $\ker D_A^-=0$. For $E=S^+$, the two degrees
are interchanged. Thus
\begin{equation}\label{eq:unit}
               R(S^-)=\one,\qquad R(S^+)=-\one .
\end{equation}
The same arguments apply to any subgroup.

\subsection{The spin characters}
By \eqref{eq:spinF}, the two-dimensional complex representations
$U_+$ and $U_-$ of $\widetilde A_5$ have adjoint modules $L_+$ and
$L_-$, respectively. In the following decompositions, we complexify
the real factors and write $M_j$ for an irreducible complex
representation of dimension $j$.
\begin{equation}\label{eq:tensors}
 U_\pm\otimes L_\pm=U_\pm+M_4,\qquad
 U_\pm\otimes L_\mp=M_6,\qquad U_\pm\otimes Y=M_4+M_6.
\end{equation}
To verify these decompositions, we lift one representative of each
conjugacy class of $A_5$ to $\widetilde A_5$. We list character
values in the order $1,2,3,5a,5b$. The corresponding class sizes
in $A_5$ are $1,15,20,12,12$.
Let $\alpha$ and $\beta$ be the angles of the two plane rotations
on $H$. For elements of orders $2$, $3$ and $5$, the pairs of
unsigned angles are $(0,\pi)$, $(0,2\pi/3)$ and $(2\pi/5,4\pi/5)$,
respectively. Write $\chi_V$ for the character of a module $V$.
The half-angle formulas $2\cos((\alpha\pm\beta)/2)$ give
\[
 \chi_{U_+}=(2,0,1,\phi,\psi),\qquad
 \chi_{U_-}=(2,0,1,\psi,\phi),
\]
where $\phi=(1+\sqrt5)/2$ and $\psi=(1-\sqrt5)/2$. Here we choose
the signs of the lifts to give these values and interchange the
labels $5a$ and $5b$ if necessary.
For the adjoint modules, $\chi_{L_\pm}=\chi_{U_\pm}^2-1$.
For $Y$, subtracting the number of fixed letters from the number
of fixed unordered pairs gives $\chi_Y=(5,1,-1,0,0)$. We obtain
\[
 \chi_{U_\pm\otimes L_\pm}-\chi_{U_\pm}=(4,0,-1,1,1),\qquad
 \chi_{U_\pm\otimes L_\mp}=(6,0,0,-1,-1).
\]
The sum of these two characters is $\chi_{U_\pm\otimes Y}$.
The covering involution acts by $-1$ on both the four-dimensional
and the six-dimensional modules, so both characters change sign
when we pass to the other lift. The two lifts therefore contribute
equally to each squared norm. Using the class sizes above, we find
that both characters have norm one. This proves \eqref{eq:tensors}
and the irreducibility of $M_4$ and $M_6$. The characters of $L_+$
and $L_-$ likewise have norm one and are distinct.

For $A_5$ itself, we have $\chi_H=(4,0,1,-1,-1)$ and
$\chi_{L_+}=(3,-1,0,\phi,\psi)$. Interchanging the last two
entries of $\chi_{L_+}$ gives $\chi_{L_-}$. The complexifications
of $\one,L_+,L_-,H,Y$ are irreducible. Since the squares of their
dimensions sum to $1+9+9+16+25=60$, they give all the irreducible
complex representations of $A_5$ up to isomorphism. In particular,
both three-dimensional types are realized over $\R$.

\section{Two instantons with prescribed symmetry}\label{sec:models}

We use the projection construction of Atiyah, Drinfeld, Hitchin
and Manin (ADHM) \cite{ADHM}. Bor and Segert
\cite[Theorem~3.2 and Corollary~3.4]{BS} discuss the relation
between equivariant ADHM data and the Dirac kernel. For comparison,
Allen and Sutcliffe \cite[Section~4]{ASut} use the rotations of the
regular $4$-simplex to construct an instanton of charge four.
Whitehead \cite[Section~5.4]{Whitehead} describes an icosahedral
example of charge eleven with an invariant axis. In our case,
$A_5$ acts irreducibly on the tangent four-plane at $q$. We must
simultaneously control the lift of $T$, the fiber representations
and the curvatures at the two points to be identified. We give the
matrices explicitly and verify the projection formula in our
conventions.

For the equivariant index we seek a virtual representation of
dimension one with both positive and negative multiplicities.
The difference $L-Y$ of the two modules arising from pairs of
letters has these properties. On restriction to the stabilizer $J$
of a pole, $L$ splits as $L_-+L_+$. Since odd permutations
interchange the two summands, inducing either one from $J$ to $G$
gives $L$. Thus
\[
        L-Y=-(Y+\delta L)+\Ind_J^G(L_-+\delta L_+).
\]
The modules $Y+\delta L$ and $L_-+\delta L_+$ have dimensions
eleven and six, respectively. This decomposition suggests taking a
background instanton of charge $-11$ and inserting an instanton of
charge $6$ at each pole. It remains to realize these modules by
instantons with the required fiber representations and curvatures.

\subsection{Projection}
Let $V$ be a real orthogonal module of dimension $d$ for $G$ or $J$.
Let $B:X\to\operatorname{Sym}(V)$ be an equivariant linear map into
the space of symmetric endomorphisms of $V$.
Write $I$ for the identity operator and $T^*$ for the metric adjoint
of a linear map $T$. All tensor products of a quaternionic space with
a real space are over $\R$.
Set $\sigma=-1$ for the negative-charge construction and $\sigma=+1$
for the positive-charge construction. Suppose that for every $p$ on
the unit sphere we have
\begin{equation}\label{eq:data}
 K=I+\sum_{i=1}^5\Gamma(e_i)\otimes B(e_i)\ge0,\qquad
 \operatorname{rank}_{\mathbb H} K=d+1,\qquad
 \mathsf Q_p=I+\sigma B(p)>0,
\end{equation}
where $e_5=q$. Set $W=\operatorname{im}K$ and regard $A=K^{1/2}$
as a map into $W$. For each $p$, let $D_p=A|_{S^\sigma_p\otimes V}$
and let $E_p$ be the orthogonal complement of $\operatorname{im}D_p$ in $W$.
By the Clifford relation,
$P_\sigma(p)\Gamma(v)P_\sigma(p)=\sigma(p,v)P_\sigma(p)$.
It follows that $D_p^*D_p=I\otimes \mathsf Q_p$.
Since $\mathsf Q_p>0$, each $D_p$ has quaternionic rank $d$.
As $\dim_{\mathbb H}W=d+1$, the spaces $E_p$ form a smooth quaternionic
line bundle $E$.
To compute the real equivariant Dirac index of $E$, we subtract the
index of $S^\sigma\otimes V$ from that of the constant bundle $W$.
The index of $W$ vanishes by positive scalar curvature.
Using $R(S^-)=\mathbf1$ and $R(S^+)=-\mathbf1$, we obtain
$R(E)=\sigma V$.
In all module computations, we may replace $W$ by the quotient of
the domain of $K$ by $\ker K$.

Let $P_E$ be the orthogonal projection onto $E_p$. Set
\[
 f=P_E A|_{S^{-\sigma}_p\otimes V},\qquad
 D'=f(I\otimes \mathsf Q_p^{-1/2}).
\]
Since $A$ is onto and $P_ED_p=0$, $D'$ is onto $E_p$.
The projected connection has curvature
\begin{equation}\label{eq:curv}
 F_E(v,w)=D'\big(F_{S^{-\sigma}}(v,w)\otimes I_V\big)(D')^*,
 \qquad
 F_{S^{-\sigma}}(v,w)=\tfrac14[\Gamma(v),\Gamma(w)]|_{S^{-\sigma}_p}.
\end{equation}
To prove \eqref{eq:curv}, let $s$ be a local section of $E$.
The normal derivative of the varying domain $S^\sigma$ in the direction $v$ is
$C_v=\sigma\Gamma(v)|_{S^\sigma_p}/2$. Differentiating
$D_p^*s=0$ in a frame parallel at $p$ gives
\[
 D_p^*d_vs=-(C_v^*\otimes I)f^*s.
\]
Thus the second fundamental form of $E\subset W$ is
\[
 \beta_v=-D_p(I\otimes \mathsf Q_p^{-1})(C_v^*\otimes I)f^*.
\]
The curvature is $F_E(v,w)=\beta_v^*\beta_w-\beta_w^*\beta_v$.
When we substitute the formula for $\beta$, the factor $D_p^*D_p$
in each product cancels one factor of $I\otimes \mathsf Q_p^{-1}$.
The identity
\[
 C_vC_w^*-C_wC_v^*=\tfrac14[\Gamma(v),\Gamma(w)]
 \qquad\text{on }S_p^{-\sigma}
\]
then gives \eqref{eq:curv}. Hence the connection is an instanton
of charge $\sigma d$ and energy $d$.

\subsection{The matrices}
Let $P_Y$ and $P_H$ denote the orthogonal projections onto $Y$ and $H$, respectively. For $x\in H$, define $C(x):L\to Y$ by
\[
 C(x)z=P_Y\big((x_i-x_j)z_{ij}\big)_{i<j},
\]
where $z_{ij}=-z_{ji}$ are the alternating edge coordinates of $z$ in $\Lambda^2\mathbb R^5$.
Define $R_x:H\to H$ by $R_x=P_H\operatorname{diag}(x)|_H$. This operator is symmetric and trace-free.
Consider the endomorphism of $L$ given by
\[
 u\wedge v\longmapsto R_xu\wedge v+u\wedge R_xv.
\]
Choose an oriented orthonormal eigenbasis of $R_x$. Since $R_x$ has trace zero, complementary pairs of basis vectors have opposite eigenvalue sums. Thus the endomorphism of $L$ interchanges the two Hodge spaces. Let $N(x):L_+\to L_-$ be its restriction to $L_+$.
We use the subscript $B$ for the background instanton and $I$ for
the instanton to be inserted. We construct the latter on a second
copy of $S^4$, the local sphere, on which $J$ acts. Set
\begin{equation}\label{eq:bg}
 V_B=Y\oplus\delta L,\qquad
 B_B(x,t)=
 \begin{pmatrix}0&\sqrt{3/5}\,C(x)\\
 \sqrt{3/5}\,C(x)^*&t{*}/5\end{pmatrix},
 \qquad\sigma_B=-1,
\end{equation}
\begin{equation}\label{eq:local}
 V_I=L_-\oplus\delta L_+,\qquad
 B_I(x,t)=\begin{pmatrix}0&N(x)\\ N(x)^*&t I/5\end{pmatrix},
 \qquad\sigma_I=+1.
\end{equation}
In the global model, odd permutations change the signs of both $*$
and $t$. In both models the off-diagonal maps have the required
sign under $T$. It follows from the definitions that $B_B$ is
$G$-equivariant and $B_I$ is $J$-equivariant.

The last assertion below determines the sign of the
interaction between these two fields.

\begin{proposition}\label{prop:models}
The data in \eqref{eq:bg} and \eqref{eq:local} satisfy \eqref{eq:data}.
The resulting line $E_B$ has index $-Y-\delta L$, and $E_I$ has index
$L_-+\delta L_+$. As $\widetilde J$-modules, the fibers satisfy
\begin{equation}\label{eq:fibers}
 E_B(q)\simeq\delta U_+,\qquad
 E_I(-q)\simeq\delta U_+,\qquad E_I(q)\simeq U_- .
\end{equation}
Identify $E_B(q)$ and $E_I(-q)$ with $\delta U_+$. Use ambient
coordinates to identify the tangent space at each pole with $H$.
Set $F_*=F_{S^+}(q)=F_{S^-}(-q)$. Then
\begin{equation}\label{eq:pair}
      F_{E_B}(q)=F_{E_I}(-q)=-\tfrac12 F_* .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Positivity on the sphere.}
We write $\|\cdot\|_{\HS}$ and $\|\cdot\|_{\rm op}$ for the
Hilbert--Schmidt and operator norms, respectively.
In the local model, let $\lambda_1,\ldots,\lambda_4$ be the eigenvalues
of $R_x$. Since they sum to zero, we have
\[
 \|N(x)\|_{\rm HS}^2
 =\tfrac12\sum_{1\le i<j\le4}(\lambda_i+\lambda_j)^2
 =\sum_{i=1}^4\lambda_i^2
 =\operatorname{tr}R_x^2.
\]
Using $P_H=I-\mathbf1\mathbf1^t/5$, where $\mathbf1$ is the column
vector of ones, we obtain $\operatorname{tr}R_x^2=\tfrac35 |x|^2$.

In the global case we have
\begin{equation}\label{eq:quartic}
 \sum_{i=1}^4\|C(e_i)\|_{\rm HS}^2=8,\qquad
 \operatorname{tr}\big((C(x)^*C(x))^2\big)
 =\tfrac{113}{75}|x|^4-\tfrac4{15}\sum_{i=1}^5 x_i^4 .
\end{equation}
Here $x_1,\ldots,x_5$ are the original coordinates of $x$.
To prove these identities, we work in the ten edge coordinates and set
\[
 P=\Lambda^2 P_H,\qquad Q=P_Y,\qquad
 D(x)=\operatorname{diag}_{i<j}(x_i-x_j).
\]
For edges $ij$ and $kl$, we have
\[
 P_{ij,kl}=(P_H)_{ik}(P_H)_{jl}-(P_H)_{il}(P_H)_{jk}.
\]
The incidence matrix has column Gram matrix $3I+\mathbf1\mathbf1^t$.
Projecting onto the orthogonal complement of its column space gives
\[
 Q_{ij,kl}=\mathbf1_{m=2}-m/3+1/6,\qquad
 m=|\{i,j\}\cap\{k,l\}|.
\]

The left-hand side of the first identity in \eqref{eq:quartic} is
\[
 \sum_{i=1}^4\operatorname{tr}\big(P D(e_i) Q D(e_i)\big).
\]
In the expansion of this sum, the ten pairs of equal edges contribute
$10\cdot(3/5)(1/2)\cdot2=6$. For the $60$ ordered pairs of edges
that share exactly one vertex, we take the signs at the shared vertex.
These pairs contribute $60\cdot(-1/5)(-1/6)=2$.
Disjoint edges contribute zero, so the sum is $8$.

The left-hand side of the second identity is
$\operatorname{tr}((PDQD)^2)$, where $D=D(x)$. This trace is a
symmetric quartic on the hyperplane $\sum_{i=1}^5 x_i=0$.
By the fundamental theorem of symmetric polynomials, it is a linear
combination of $|x|^4$ and $\sum_{i=1}^5 x_i^4$.
To determine the two coefficients, we evaluate the trace at two points.
We compute the last column by summing $(PDQD)_{ab}(PDQD)_{ba}$ over
all ordered pairs of edges $a,b$.
\[
 \begin{array}{c|r|r|r}
 x& |x|^4&\sum x_i^4&\operatorname{tr}((PDQD)^2)\\ \hline
 (4,-1,-1,-1,-1)&400&260&1600/3\\
 (3,3,-2,-2,-2)&900&210&1300
 \end{array}
\]
The two rows give the coefficients $113/75$ and $-4/15$, respectively,
as in \eqref{eq:quartic}.

Thus in the global case, for $x\ne0$ we have
\[
 \|C(x)\|_{\rm op}^2\le\sqrt{113/75}\,|x|^2<5|x|^2/4.
\]
In both cases the squared operator norm of the scaled off-diagonal
block is at most $3|x|^2/4$. The first diagonal block of $I\pm B(p)$
is the identity. Since $|x|^2=1-t^2$ on the sphere, eliminating this
block gives the following lower bound for the Schur complement:
\[
 1-|t|/5-3(1-t^2)/4\ge71/300>0.
\]
This proves the last part of \eqref{eq:data} on the whole sphere,
including the poles.

\emph{Ranks.}
To verify the rank in \eqref{eq:data}, write
$Z=\sum_{i=1}^4\Gamma(e_i)\otimes M(e_i)$ for the upper
off-diagonal block of $K$. In the global case set
$M=\sqrt{3/5}\,C$ and $D_0=*$. In the local case set $M=N$ and
$D_0=I$. Eliminating the upper identity block of $K$ leaves the
Schur complement
\[
 I+\tfrac15\Gamma(q)\otimes D_0-Z^*Z
\]
on the second summand.
The map $Z$ reverses the spin sign. In the global case, $Z$ maps
$U_s\otimes\delta L$ to $U_{-s}\otimes Y$ for $s=+,-$.
By \eqref{eq:tensors}, the source has three pairwise inequivalent
constituents for each fixed $s$. With the $\delta$ twist understood,
$L_s$ contributes $U_s$ and $M_4$, and $L_{-s}$ contributes $M_6$.
Since the target has no constituent equivalent to $U_s$, $Z$ vanishes
on the two-dimensional summand $U_s$.
In the local case, $Z$ maps $U_s\otimes\delta L_+$ to
$U_{-s}\otimes L_-$. For $s=+$, $Z$ vanishes on $U_+$ because
$U_-$ is the only two-dimensional summand in the target.
For $s=-$, the source is irreducible of dimension six.

In each construction, $Z^*Z$ has trace $24/5$ on every block
$U_s\otimes\delta L_r$ that occurs.
For $i,j\le4$, the Clifford trace of $\Gamma(e_i)\Gamma(e_j)$
on $U_s$ is $2\mathbf1_{i=j}$. Thus the trace of $Z^*Z$ on
this block is $2\sum_i\|M(e_i)|_{L_r}\|_{\rm HS}^2$.
In the global case, the two Hodge halves contribute equally to
\eqref{eq:quartic} because odd permutations interchange them.
In the local case, we obtain the trace from the norm of $N$.
By Schur's lemma, $Z^*Z$ acts by a scalar on each of the
constituents $M_4$ and $M_6$. The trace calculation gives
$6/5$ on $M_4$ and $4/5$ on $M_6$.
The operator $I+\Gamma(q)\otimes D_0/5$ acts by the same
scalars on these constituents. Thus the Schur complement
vanishes except on the two-dimensional summands, where it has
eigenvalue $6/5$.
It follows that $K$ is positive semidefinite. Its quaternionic
rank is $10+2=12$ in the global case and $6+1=7$ in the local
case. This completes the verification of \eqref{eq:data}.

\emph{Fibers.}
Completing the square in the quadratic form of $K$ replaces
$(u,v)$ by $(u+Zv,v)$. This change of variables is equivariant,
so the quotient by $\ker K$ is isomorphic to the sum of the upper
module and the image of the Schur complement. Thus, as
$\widetilde J$-modules, the constant target spaces are
\[
 W_B=(S\otimes Y)+\delta(U_++U_-),\qquad
 W_I=(S\otimes L_-)+\delta U_+.
\]
To obtain $E_B(q)$ in \eqref{eq:fibers}, we subtract
$U_-\otimes (Y+\delta L)$ from $W_B$. The constituents $M_4$ and
$M_6$ in $U_+\otimes Y$ cancel their counterparts in
$U_-\otimes\delta L$. In both tensor products, the lift of $T$
acts by $+1$ on these constituents.
For $E_I(-q)$, we subtract $U_-\otimes(L_-+\delta L_+)$ from
$W_I$. Here $U_+\otimes L_-$ cancels $U_-\otimes\delta L_+$.
For $E_I(q)$, we subtract $U_+\otimes(L_-+\delta L_+)$ from
$W_I$ instead. Each of the irreducible two-dimensional complex
modules admits an invariant quaternionic structure unique up to
unit phase. We may therefore choose the equivalences to be
quaternionic unitary.

\emph{Curvature.}
The equality defining $F_*$ follows from \eqref{eq:spinF}.
For both $(B,q)$ and $(I,-q)$, the complementary spin line
$S_p^{-\sigma}$ is $U_+$ and the fiber $E_p$ is equivalent to
$\delta U_+$. Since $A^*E_p\perp S_p^\sigma\otimes V$, we have
$A^*E_p\subset U_+\otimes V$. By \eqref{eq:tensors}, the unique
copy of $\delta U_+$ in $U_+\otimes V$ lies in
$U_+\otimes\delta L_+$. The operator $Z$ vanishes on this copy,
so $K$ acts on it by $6/5$. For $x\in E_p$, the identity
$A^*A=K$ then gives
\[
        A^*(AA^*x)=KA^*x=\tfrac65 A^*x.
\]
Since $A^*:W\to S\otimes V$ is injective, we obtain
$AA^*|_{E_p}=\tfrac65 I$. The operator $I\otimes \mathsf Q_p$
acts on the same copy of $\delta U_+$ by $4/5$. Thus
\[
        D'(D')^*=\tfrac54 P_E AA^*|_{E_p}=\tfrac32 I.
\]

In each case, the columns of $D'$ in \eqref{eq:curv} define an
equivariant real linear map
\[
 V\longrightarrow\operatorname{Hom}_{\mathbb H}(U_+,\delta U_+)
 =\delta(\mathbb R\oplus L_+).
\]
The scalar component vanishes, since neither $V_B$ nor $V_I$
contains $\delta\mathbf1$ and $Y$ has no nonzero $A_5$-invariant
vectors. In an orthonormal basis of $V$, we may therefore write
the columns of $D'$ as imaginary quaternions $a_j$. Since $D'$ is
surjective, at least one $a_j$ is nonzero. The symmetric endomorphism
of the imaginary quaternions
\[
        v\longmapsto\sum_j a_j v\bar a_j
\]
commutes with the irreducible action of $A_5$ and is therefore
scalar. Conjugation by a unit imaginary quaternion is a half turn,
so the trace of the endomorphism is $-\sum_j |a_j|^2$.
From $D'(D')^*=\tfrac32 I$ we obtain $\sum_j|a_j|^2=3/2$.
The scalar is one third of the trace, hence $-1/2$.
Applying \eqref{eq:curv} proves \eqref{eq:pair}.
\end{proof}

\section{Insertion at two antipodal points}\label{sec:insert}

\subsection{The change of index}
Clutching classes are additive under direct sum. Applying this fact
at every point of an orbit gives an excision formula for the index
\eqref{eq:dirac}. We give the bundle argument since the original
and replacement fibers need not be equivalent as representations
of the lifted stabilizer.

Let $p\in S^4$ have stabilizer $J_p\subset G$. Choose a ball about
$p$ whose distinct $G$-translates are disjoint. Use radial transport
to trivialize a bundle $E_0$ over the ball with fiber $V$.
Replace $E_0$ inside the ball by the trivial bundle with fiber $U$.
Glue this bundle to $E_0$ outside the ball by a
$\widetilde J_p$-equivariant transition function $f(u):U\to V$
on the sphere of directions at $p$. The map $f(u)$ is unitary for
each direction $u$. Make the same replacement on the other
translates of the ball to obtain $E_1$.

The local sphere is the one-point compactification of $T_pS^4$.
Stereographic projection identifies it with the original oriented
sphere so that the origin corresponds to $p$ and infinity to $-p$.
On this sphere, take the trivial bundle with fiber $U$ over the
ball and the trivial bundle with fiber $V$ over the exterior,
including the point at infinity. Glue them along the boundary
using the same transition function $f$ to obtain $E_{\rm loc}$.
Then
\begin{equation}\label{eq:exc}
      R(E_1)-R(E_0)=\Ind_{J_p}^{G}R(E_{\rm loc}).
\end{equation}
Here induction means taking one copy of $R(E_{\rm loc})$ for
each coset in $G/J_p$. The $J_p$-action on the copy over the
identity coset determines the $G$-action.

Take the direct sum of $E_1$ and the constant bundle with fiber
$\Ind_{\widetilde J_p}^{\widetilde G}V$. Near $p$, use the copy of
$V$ corresponding to the identity coset. On the inner side of the
seam, apply the map
\[
 P:U\oplus V\longrightarrow V\oplus U,\qquad P(a,b)=(-b,a).
\]
On the outer side, apply a real rotation $R_\theta$ to the two
copies of $V$. Let $\theta$ decrease smoothly from $\pi/2$ at the
seam to zero before the end of the trivializing collar. The identity
\[
 R_{\pi/2}
 \begin{pmatrix} f&0\\0&I_V\end{pmatrix}
  =\begin{pmatrix} I_V&0\\0&f\end{pmatrix}P
\]
shows that these changes move the local transition map $f$ to the
added summand. Both changes are equivariant under the stabilizer
of $p$, so we can translate them to the other balls using the
corresponding coset summands. The resulting bundle is the direct
sum of $E_0$ and the translates of $E_{\rm loc}$.
The constant bundle has index zero. The Dirac operators on the
translated summands are conjugate, and the group permutes them.
The covering kernel acts trivially on the kernel of each operator.
This proves \eqref{eq:exc}. We may move the seam by a positive
dilation since every such dilation is equivariantly isotopic to
the identity.

\subsection{The trial connection}
Taubes \cite{Taubes} used annuli to glue connections, as did Martinazzi
and Rivi\`ere in their one-instanton insertion \cite[Theorem~3]{MR}.
Here we insert an instanton of charge six at each pole. For the
framings allowed by the stabilizers, we compute how the interaction
with the background changes the energy.
The obstructions studied in \cite{Yin,WY} concern sequences of
solutions to the Yang--Mills equation. The connections we construct
serve as initial data for the Yang--Mills flow.

\begin{proposition}\label{prop:trial}
For every sufficiently small $\eta>0$, there is a smooth invariant
connection $A_\eta$ on a bundle $E$ such that
\[
 R(E)=L-Y,\qquad E_q\simeq U_-,\qquad
 \EE(A_\eta)=23-6\eta^2+o(\eta^2).
\]
In particular, $k(E)=1$ and $\EE(A_\eta)<23$.
\end{proposition}

\begin{proof}
Write $c_B=c_I=1/2$ for the positive coefficients in
\eqref{eq:pair}. We keep the subscripts to distinguish their origins.
Use the chart
\[
 p(z)=\frac{(2z,1-|z|^2)}{1+|z|^2},\qquad
 z\in H,\qquad \rho=|z|,\qquad u=z/\rho .
\]
On a small ball about $q$, put the background connection $A$ in
radial gauge. Then $A=O(\rho)$, and its curvature at $z=0$ in this
chart is $F_0=-4c_B F_*$.
For $\eta>0$, rescale the local connection by pulling it back under
the map $p(z)\mapsto p(z/\eta)$. For the exterior gauge, use the
radial gauge based at $-q$ in the chart
\[
 w\longmapsto\frac{(2w,|w|^2-1)}{1+|w|^2},\qquad
 w=\frac{\eta z}{\rho^2}.
\]
The rescaling preserves orientation because the inversion in the
formula for $w$ cancels the change of orientation between the two
pole charts. Identify the two gauge fibers by \eqref{eq:fibers}.
Parallel transport along the radial lines makes both gauges equivariant.
In the exterior gauge, the radial gauge formula gives the connection
one-form by integrating the curvature along radial segments. The chart
contributes a factor of four, so in $w$-coordinates the one-form is
\[
 -2c_I\iota_w F_*+O(|w|^2).
\]
We pull this form back by $w=\eta z/\rho^2$, using
$|dw|=O(\eta/\rho^2)$ and the identity
$2\iota_u F_*=\Gamma(u)d\Gamma(u)|_{U_+}$ on the unit three-sphere.
For $\eta/\rho$ small, the resulting local connection form $B_\eta$
satisfies
\begin{equation}\label{eq:tail}
 B_\eta=-c_I\frac{\eta^2}{\rho^2}\Gamma(u)\,d\Gamma(u)|_{U_+}
            +O(\eta^3/\rho^4)
\end{equation}
in the Euclidean norm, in which $|d\Gamma(u)|=O(\rho^{-1})$.
In the inner gauge, we use the smooth local connection itself.

To derive the expansion at $-q$, let $a$ be a smooth potential in
radial gauge in the $w$-coordinates. Differentiating $t a_j(tw)$
with respect to $t$ and using $w^i a_i(w)=0$, we obtain
\[
       a_j(w)=\int_0^1 t\,w^i(F_a)_{ij}(tw)\,dt
             =\tfrac12 w^i(F_a)_{ij}(0)+O(|w|^2),
\]
where we sum over $i$.

To glue the two connections, choose a smooth cutoff function $\chi$
that increases from zero to one on $[1,2]$ and is constant on either
side of this interval. Set
\[
 r=\eta^{3/4},\quad R=\eta^{1/4},\quad
 h=\chi(\rho/r),\qquad b=1-\chi(\rho/R).
\]
On the overlap, take the connection form $hA+bB_\eta$. For $\rho<r$,
this gives the exact local model, which extends smoothly in the inner
gauge. For $\rho>2R$, it agrees with the background connection.
Use an odd permutation to translate the construction to $-q$.
By $J$-equivariance, the result does not depend on the choice of odd
permutation. The two balls are disjoint for small $\eta$.

Applying \eqref{eq:exc} with $E_0=E_B$, $E_{\rm loc}=E_I$ and
$J_p=J$, we obtain the real equivariant index of the resulting bundle
\begin{equation}\label{eq:trialindex}
 R(E)=-(Y+\delta L)+\operatorname{Ind}_{J}^{G}(L_-+\delta L_+)
      =L-Y .
\end{equation}
In the last step we used $\Ind_J^G L_\pm=L$ and
$\Ind_J^G(\delta L_+)=\delta L$, since odd permutations interchange
the two Hodge spaces of $H$. Taking dimensions in \eqref{eq:trialindex}
gives $k=1$. At $q$ the new fiber is $E_I(q)\simeq U_-$ by
\eqref{eq:fibers}.

\emph{Energy.}
By conformal invariance, we can compute the change in anti-self-dual
energy in flat coordinates. Since the local model is exactly self-dual,
the anti-self-dual part of the new curvature vanishes on the inner ball.
On the common annulus, the change in anti-self-dual curvature is
\[
\begin{aligned}
 F_{hA+bB_\eta}^- - F_A^-
 &= F_{hA}^- - F_A^- + (db\wedge B_\eta)^-
      +(b^2-b)(B_\eta\wedge B_\eta)^-\\
 &\quad+hb(A\wedge B_\eta+B_\eta\wedge A)^- .
\end{aligned}
\]
The term $F_{hA}^- - F_A^-$ is bounded and supported on a set
of volume $O(r^4)=O(\eta^3)$. By \eqref{eq:tail}, the mixed term
is $O(\eta^2/\rho^2)$ for $r\le\rho\le 2R$ and vanishes elsewhere.
Its $L^1$ norm is $O(\eta^2 R^2)$, and its squared $L^2$ norm
is $O(\eta^4|\log\eta|)$.
On the outer annulus, the quadratic cutoff term is $O(\eta^4/R^6)$
and has $L^1$ norm $o(\eta^2)$. The derivative term
$(db\wedge B_\eta)^-$ is $O(\eta^2/R^4)$ and has $L^1$ norm
$O(\eta^2)$. Both terms have squared $L^2$ norms $o(\eta^2)$.
The part of the derivative term that comes from the remainder in
\eqref{eq:tail} has $L^1$ norm $O(\eta^3/R)=o(\eta^2)$.
By Cauchy--Schwarz, all pairings among the error terms are $o(\eta^2)$.
Of the pairings with the original curvature, only the one involving
the derivative term can contribute at order $\eta^2$.
Since $F_A=F_0+O(R)$ on the outer annulus, it suffices to pair
$db\wedge B_\eta$ with $F_0$.

We use the Euclidean norm on the imaginary quaternions. The change
in the integral of $|F^-|^2$ over one ball is
\begin{align*}
 2\int\langle F_0,db\wedge B_\eta\rangle+o(\eta^2)
 &=2c_I\eta^2\int_{S^3}\langle\iota_u F_0,
                  \Gamma(u)d\Gamma(u)|_{U_+}\rangle+o(\eta^2)\\
 &=-8c_Ic_B|S^3|\,|F_*|^2\eta^2+o(\eta^2).
\end{align*}
The radial integral of $b'$ is $-1$, giving the first equality.
For the second, we use the identity
\[
 \frac{1}{|S^3|}\int_{S^3}\langle\iota_u\alpha,\iota_u\beta\rangle
 =\frac12\langle\alpha,\beta\rangle
\]
for two-forms $\alpha$ and $\beta$. This identity follows since
the average of $u_i u_j$ over $S^3$ is $\mathbf1_{i=j}/4$.
The Clifford commutator formula gives $|F_*|^2=6/4$.
We substitute this value and $|S^3|=2\pi^2$, divide by $4\pi^2$,
and sum over both balls to obtain
\begin{equation}\label{eq:trialenergy}
 \begin{aligned}
 \EE_-(A_\eta)&=11-12c_Ic_B\eta^2+o(\eta^2)
                =11-3\eta^2+o(\eta^2),\\
 \EE(A_\eta)&=1+2\EE_-(A_\eta)=23-6\eta^2+o(\eta^2).
 \end{aligned}
\end{equation}
This proves the proposition.
\end{proof}

\section{Curvature and three Dirac zero modes}\label{sec:modes}

A zero mode is a section in the kernel of one of the two
operators in \eqref{eq:dirac}. We need an estimate that holds
even for connections obtained by cutting off a potential on an
annulus. We therefore do not assume that the connection satisfies
any field equation.

The single-spinor argument uses the refined Kato inequality
\cite[Lemma~3.1]{Feehan} and the exponent in
\cite[Section~4.2]{Feehan}. A related application to the Yamabe
constant uses a $\Spin^c$ determinant line
\cite[proof of Theorem~6]{GL98}. Here the twisting bundle is an
$\SU(2)$ bundle. Estimating the lengths of the three spinors
separately would give only the first assertion below. To prove the
second, we retain the derivatives of their pairwise inner products.

\begin{theorem}\label{thm:modes}
Let $A$ be a smooth $\mathrm{SU}(2)$ connection on the round
four-sphere. If the real kernel of $D_A^\pm$ is nonzero, then
$\mathcal E_\pm(A)\ge1$. Suppose also that $A$ is invariant
under a lifted $A_5$ action as in Section~\ref{sec:spin}.
If this kernel contains a real three-dimensional irreducible
$A_5$-module $W$, then $\mathcal E_\pm(A)\ge2$.
\end{theorem}

\subsection{A family of test functions}
We first prove the stronger assertion. Since both chiralities have
the same local quaternionic linear algebra, we use the notation
for negative chirality.
Let $d\mu$ be the volume measure on $S^4$ normalized to have total
mass one. Give $W$ an invariant inner product and choose a nonzero
equivariant map $\Psi:W\to\ker D^-_A$.
At each point of $S^4$, $\Psi$ is a linear map from the Euclidean
three-space $W$ to a Euclidean four-space. Write $w=|\Psi|$ for its
pointwise Hilbert--Schmidt norm.
On $\{w>0\}$ the endomorphism $M$ defined by
\begin{equation}\label{eq:M}
 M=w^{-2}\Psi^*\Psi,\quad s=(3\tr M^2-1)/2,\quad
 c=(429+104s)/1000,\quad d=1-sc^2
\end{equation}
is positive semidefinite and has trace one. Thus $0\le s\le 1$,
with $s=0$ when $M=I/3$ and $s=1$ when $M$ has rank one.
Let $S^2$ be the unit sphere in $W$, with probability measure
$d\sigma$. For $a\in S^2$, set
\[
 q_a(M)=\sqrt d+\sqrt5\,c\,(3a^tMa-1)/2,\qquad
 P(M)=\sqrt{(1+8s)/9}.
\]
For any symmetric matrix $M$ of trace one, we have
\[
 \int a^tMa\,d\sigma=\tfrac13,\qquad
 \int(a^tMa)^2\,d\sigma=\tfrac{1+2\tr M^2}{15}.
\]
These identities follow by diagonalizing $M$ and using
$\int a_i^4\,d\sigma=1/5$ and $\int a_i^2a_j^2\,d\sigma=1/15$
for $i\ne j$. Hence
\begin{equation}\label{eq:normq}
 \int q_a^2\,d\sigma=1,\qquad \int q_a\,dq_a\,d\sigma=0 .
\end{equation}
We also have $q_a\ge\sqrt{1-(.533)^2}-\sqrt5\cdot.533/2>0$.
We choose the affine function $c$ in \eqref{eq:M} to satisfy two
inequalities. The first bounds the cost of differentiating $q_a$.
The second measures the gain from averaging $q_a^4$ over a finite
orbit. All terminating decimals below denote exact rational numbers.

\subsection{The differential inequality}
The following estimate retains the refined Kato term $\frac43|dw|^2$
and also controls the average of $|dq_a|^2$ over $a$. We need both
terms to apply the Sobolev inequality to $w^{2/3}q_a$.

\begin{lemma}\label{lem:joint}
On the open set where $w>0$, we have
\begin{equation}\label{eq:joint}
 |\nabla\Psi|^2\ \ge\ \frac43|dw|^2+
                 \frac32 w^2\int |dq_a|^2 d\sigma(a).
\end{equation}
Here $dq_a$ denotes the differential of $q_a$ on $S^4$ with $a$ held fixed.
\end{lemma}

\begin{proof}
Fix a point $p$ where $w>0$ and rescale $\Psi$ by a constant so that
$w(p)=1$. Choose an orthonormal basis of $W$ that diagonalizes $M(p)$,
and write $m=(m_1,m_2,m_3)^t$ for the vector of corresponding
eigenvalues. The columns $\Psi_i(p)$ are then mutually orthogonal
and have lengths $t_i=\sqrt{m_i}$. We keep this basis fixed near $p$
so that no derivatives of eigenvectors appear.

In fixed frames, a quaternionic homomorphism between lines is
represented by a quaternion. Clifford multiplication acts on the
right in these coordinates. We conjugate the quaternion so that
Clifford multiplication acts on the left.
We normalize the nonzero columns $\Psi_i$ and complete the resulting
vectors to an oriented orthonormal frame. Changes of spin and twist
frames act through the two factors of $\Sp(1)\times\Sp(1)$, which
together cover $\SO(4)$. We can therefore choose the spin and twist
frames so that $\Psi_i=t_i e_i$ with
$(e_1,e_2,e_3)=(\mathbf i,\mathbf j,\mathbf k)$, even if a column
vanishes. Clifford multiplication from one half-spin space to the
other identifies the tangent space isometrically with $\HH$.
Set $e_0=1$ and choose tangent coordinates corresponding to the
basis $(e_0,e_1,e_2,e_3)$ under this identification. Then the
derivatives $\xi_{li}=\nabla_l\Psi_i$ satisfy
\[
                   \mathcal C(\xi)_i=\sum_{l=0}^3e_l\xi_{li}=0
                   \qquad (1\le i\le3).
\]
Let $z=\sum_l z_l e_l\in\HH$ and let $A_i\in\HH$ be test columns.
On the full space of arrays $\xi$, the vector $(z_l A_i)_{li}$
represents the functional $\xi\mapsto\sum_{l,i}z_l(\xi_{li},A_i)$.
To represent its restriction to $\ker\mathcal C$, we project this
vector orthogonally onto $\ker\mathcal C$. Since
$\mathcal C\mathcal C^*=4I$, the orthogonal projection is
$I-\mathcal C^*\mathcal C/4$. Thus the inner product of two such
projected vectors is
\begin{equation}\label{eq:gram}
 (z,z')\sum_i(A_i,A'_i)-\tfrac14\sum_i(zA_i,z'A'_i),
\end{equation}
where parentheses denote the real inner product.

We apply \eqref{eq:gram} to the six coordinates of $d(\Psi^*\Psi)$.
The diagonal test $j$ uses the $jj$-entry and has
$A_j=2\sqrt{m_j}e_j$. For cyclic $(i,j,k)$, the off-diagonal
test $i$ uses $\sqrt2$ times the $jk$-entry and has
\[
 A_j=\sqrt{2m_k}e_k,\qquad A_k=\sqrt{2m_j}e_j.
\]
In each off-diagonal test $i$, we make the orthogonal change
$z\mapsto ze_i$ in the tangent argument. The resulting Gram
matrix is scalar on the tangent factors, since each pairing is
a multiple of $(z,z')$.
For example, when we pair the diagonal test $j$ with the
off-diagonal test $i$, the first term in \eqref{eq:gram} vanishes.
Since $e_i e_k=-e_j$, the second term gives
\[
 -\tfrac14 (2t_jze_j,\sqrt2\,t_kz'e_i e_k)
              =\tfrac{t_jt_k}{\sqrt2}(z,z').
\]
Pairing the diagonal test $k$ with the same off-diagonal test
reverses the sign. Two distinct off-diagonal tests have only
one column in common. For tests $1$ and $2$, this is the third
column. Since $e_1e_2=-e_2e_1$, their pairing is
$t_1t_2(z,z')/2$. The self-pairing is $3m_j(z,z')$ for the
diagonal test $j$ and $3(1-m_i)(z,z')/2$ for the off-diagonal
test $i$.

At our point, $dw=\tfrac12\tr d(\Psi^*\Psi)$, so the Gram
matrix of $dw$ is $3I_4/4$. When we subtract $2M\,dw$ from
$d(\Psi^*\Psi)$, the cross terms between $dw$ and $dM$ vanish.
Thus the Gram matrix of $dM$ in the rotated coordinates is
$K_0\otimes I_4$. To describe the blocks of $K_0$, put
\[
 D=\diag(m_1,m_2,m_3),\quad
 J_0=\begin{pmatrix}0&-1&1\\1&0&-1\\-1&1&0\end{pmatrix},
 \qquad r=(m_2m_3,m_3m_1,m_1m_2)^t .
\]
The preceding pairings give
\begin{equation}\label{eq:Kzero}
 K_0=\begin{pmatrix}3(D-mm^t)&U\\ U^t&V\end{pmatrix},\quad
 U=J_0\diag(\sqrt{r_i/2}),\
 V_{ih}=\begin{cases}
  3(1-m_i)/2 & i=h,\\
  \sqrt{m_i m_h}/2 & i\ne h .
 \end{cases}
\end{equation}

In these coordinates, set
\[
 \lambda=(m_1,m_2,m_3,0,0,0)^t,\qquad a_0=104/1000,\qquad
 b=4a_0c+4a_0^2s+c^4.
\]
The quadratic form $\frac32\int |dq_a|^2d\sigma$ in $dM$ has matrix
\[
 N=\frac94c^2 I_6+\frac{27b}{8d}\lambda\lambda^t.
\]
To compute $N$, we use the map
\[
 M\longmapsto \big(\sqrt d,\sqrt{3/2}\,c(M-I_3/3)\big).
\]
The squared distance between the images of $M$ and $M'$ is
$\|q_a(M)-q_a(M')\|_{L^2(d\sigma)}^2$. This follows by polarizing
the second moment identity for $a^tMa$ on the space of trace-free
symmetric matrices. Differentiating the map and taking the squared
norm, we obtain
\[
\begin{aligned}
 \int |dq_a|^2d\sigma
 &=\tfrac32 c^2|dM|^2+
 \left(\frac{(c^2+2sa_0 c)^2}{4d}+ca_0+sa_0^2\right)(ds)^2\\
 &=\tfrac32 c^2|dM|^2+\frac b{4d}(ds)^2 .
\end{aligned}
\]
We substitute $ds=3\langle\lambda,dM\rangle$ and multiply by $3/2$
to obtain $N$. The separate rotations of the off-diagonal tangent
arguments preserve $|dM|^2$. Since the off-diagonal coordinates of
$\lambda$ vanish, these rotations also preserve $ds$ and hence the
quadratic form.

Let $T$ be the map on $\ker\mathcal C$ with components
$2\,dw/\sqrt3$ and $N^{1/2}dM$. Then $TT^*$ is block diagonal
with blocks $I_4$ and $(N^{1/2}K_0N^{1/2})\otimes I_4$.
By Appendix~\ref{sec:cert}, every eigenvalue of the second block
is strictly less than one. Thus $\|T\|^2=\|TT^*\|=1$.
Undoing the constant rescaling in the inequality
$\|T\xi\|\leq\|\xi\|$ gives \eqref{eq:joint}.
\end{proof}

\subsection{Averaging over the icosahedral group}
Let $A_5$ act on $W$ by either of its irreducible real
three-dimensional representations. Write $\mathbb E_g$ for averaging
over $A_5$. Nonzero $A_5$-invariant spherical harmonics exist in
degree six but not in degrees two, four, or eight. For the general
enumeration, see Meyer \cite[Section~III]{Meyer}. We give the short
character calculation for these four degrees and use it to estimate
the orbit averages of $q_a(M)^4$.

\begin{lemma}\label{lem:orbit}
If $M$ is positive semidefinite and has trace one, then
\begin{equation}\label{eq:orbit}
 \int_{S^2}\!\left(\mathbb E_g q_{ga}(M)^4\right)^{1/2}\,d\sigma(a)
 \ \ge\ \sqrt{2}\,P(M).
\end{equation}
\end{lemma}

\begin{proof}
Since $A_5$ is simple, this nontrivial orthogonal representation
is faithful and has determinant one. If $s\le 7/16$, then \eqref{eq:normq} and
$\sqrt{\mathbb E_g q_{ga}^4}\ge\mathbb E_g q_{ga}^2$ show that the integral
is at least one. This suffices since $2P^2\le1$.
Now suppose that $s>7/16$ and let $t$ be the largest eigenvalue of $M$.
Since $\operatorname{tr}M^2>1/2$, we have $t>1/2$. The inequality
$\operatorname{tr}M^2\le t^2+(1-t)^2$ then gives $t\ge\ell$, where
$\ell=1/2+\sqrt{(s-1/4)/3}$. Thus $3/4\le \ell\le 1$ and
$s=3\ell^2-3\ell+1$. Choose a unit eigenvector $n$ of $M$ with eigenvalue $t$.

Let $y=(a,n)^2$, $A=1/4$ and $B=1787/1000$. We first show that
\[
 q_a\ge \sqrt d+\sqrt5\,c(3\ell y-1)/2
          \ge P(M)(A+By).
\]
Set $u=1-\ell\in[0,1/4]$. Then $s=1-3u+3u^2$ and
$c=.533-.312u(1-u)$. Since $s\mapsto sc^2$ is increasing and convex,
$\sqrt d$ is concave in $u$. The identity
$P^2=1/3+(8/3)(u-1/2)^2$ shows that $P$ is convex in $u$.
Thus, to prove the linear bounds
\[
 \sqrt d\ge .846+.4u,\qquad P\le 1-1.17u,
\]
it suffices to check them at $u=0$ and $u=1/4$. At both endpoints
the bounds follow by squaring.
The second inequality in the claim compares two affine functions of $y$,
so it suffices to check it at $y=0$ and $y=1$.
At $y=0$, we use $c\le .533$ and $\sqrt5<2.2361$ to obtain
\[
 \sqrt d-\sqrt5\,c/2\ge .846-2.2361\cdot .533/2>1/4\ge P(M)A.
\]
At $y=1$, we have $(3\ell-1)/2=1-1.5u$ and $A+B=2.037$.
Since $c\ge .533-.312u$ and $\sqrt5>2.236$, it suffices to show that
\[
 .846+.4u+2.236(.533-.312u)(1-1.5u)
       \ \ge\ 2.037(1-1.17u).
\]
The left-hand side minus the right-hand side is
\[
           \frac{197}{250000}+\frac{37247}{125000}u
                       +\frac{65403}{62500}u^2>0.
\]

Put $\mathcal H(v)=(A+Bv^2)^4$ and $Q(a)=\mathbb E_g \mathcal H((ga,n))$.
Let $P_j$ be the Legendre polynomial of degree $j$ normalized by $P_j(1)=1$, and put
\[
 D=\int_0^1 \mathcal H(v)\,dv,\qquad
 C=\int_0^1 \mathcal H(v)P_6(v)\,dv.
\]
We show that
\[
 \int Q\,d\sigma=D,\qquad
 \int(Q-D)^2\,d\sigma\le 13 C^2.
\]
For each fixed $g$, the inner product $(ga,n)$ is uniformly distributed
on $[-1,1]$ with respect to $d\sigma(a)$. Since $\mathcal H$ is even,
the mean of $Q$ is $D$.

To bound the variance, expand $\mathcal H$ in Legendre polynomials of
even degree at most eight. By the Legendre equation, each zonal function
$P_j((a,n))$ is a spherical harmonic of degree $j$.
In each degree, averaging over the group gives the orthogonal projection
onto the invariant subspace. The trace of this projection equals both
the dimension of the invariant subspace and the group average of the
character $\chi_j$.

The spherical harmonic basis in degree $j$ has azimuthal frequencies
$-j,\ldots,j$, so the character of a rotation through angle $\theta$ is
$\chi_j(\theta)=1+2\sum_{k=1}^j\cos(k\theta)$.
The group has $15$ half-turns, $20$ rotations of order three
and $24$ of order five. Squaring gives a bijection between the rotations
of order five with absolute angle $2\pi/5$ and those with absolute angle
$4\pi/5$, so there are $12$ of each. Thus
\[
 \frac{2j+1+15\chi_j(\pi)+20\chi_j(2\pi/3)
       +12\chi_j(2\pi/5)+12\chi_j(4\pi/5)}{60}=0
       \qquad(j=2,4,8).
\]
The same average for $j=6$ is one.

Averaging leaves the constant term $D$ unchanged and sends the terms
of degrees $2,4,8$ to zero. Thus $Q-D$ is the orthogonal projection
of the degree-six term $13 C P_6((a,n))$ onto the invariant subspace.
By Legendre orthogonality, this term has squared $L^2(\sigma)$-norm
$13 C^2$ before projection. The variance bound follows since orthogonal
projection cannot increase the norm.

We write $Q=(\sqrt Q)^{2/3}(Q^2)^{1/3}$ and apply H\"older's inequality to obtain
\[
 \left(\int\sqrt Q\,d\sigma\right)^2
 \ge \frac{D^3}{\int Q^2\,d\sigma}
 \ge \frac{D^3}{D^2+13C^2}.
\]
To estimate the last fraction, we use the identity
$16P_6(v)=231v^6-315v^4+105v^2-5$. Integration gives
\[
 D=\sum_{j=0}^4\binom4j\frac{A^{4-j}B^j}{2j+1}>2.22,
 \qquad 0<C=64\left(\frac{AB^3}{3003}+\frac{B^4}{6435}\right)<.132 .
\]
These bounds imply $D^2(D-2)>13\cdot2 C^2$, so
$D^3/(D^2+13C^2)>2$. Since
$\mathbb E_g q_{ga}^4\ge P(M)^4 Q(a)$, the required estimate
\eqref{eq:orbit} follows.
\end{proof}

\subsection{Integration}
Under stereographic projection, the critical Sobolev inequality on the
sphere is equivalent to the sharp Euclidean inequality of Aubin
\cite{Aubin} and Talenti \cite{Talenti}. For the spherical interpolation
inequalities, see Bidaut-V\'eron and V\'eron \cite[Corollary~6.2]{BV}
and Beckner \cite{Beckner}. We use the normalization of Dolbeault,
Esteban, Kowalczyk and Loss with $p=d=4$. Here $W^{1,2}$ is the space
of square-integrable functions whose weak first derivatives are also
square-integrable.

\begin{lemma}[{\cite[Theorem~1.1 and (1.1)]{DEKL}}]\label{lem:sob}
Equip $S^4$ with the probability measure $d\mu=\dv/\vol(S^4)$.
Then every $v\in W^{1,2}(S^4)$ satisfies
\[
              \|v\|_{L^4(d\mu)}^2
                 \le\int_{S^4}(v^2+\tfrac12|dv|^2)\,d\mu .
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:modes}]
In the Lichnerowicz formula for $D_A^+D_A^-$, the curvature of the
twisting bundle contributes the real endomorphism
$\mathcal R=\mathcal R_-$. This endomorphism is trace-free and has
Hilbert--Schmidt norm $2\sqrt2|F_A^-|$.
To see this, let $e_1,e_2,e_3$ be orthogonal imaginary units in $\HH$.
The three orthonormal anti-self-dual two-forms act by $\sqrt2 e_i$
on one side of the quaternionic fiber, and the orthonormal twist
generators act by $e_j$ on the other.
For left and right multiplication $L_a$ and $R_b$ on $\HH$,
a calculation in the quaternion basis gives
\[
 \tr_{\R}(L_aR_b)=4\operatorname{Re}(a)\operatorname{Re}(b).
\]
Thus the nine products $\sqrt2 L_{e_i}R_{e_j}$ are trace-free.
Applying the same identity to $(L_{e_i}R_{e_j})^*L_{e_h}R_{e_k}$
shows that these products are pairwise orthogonal and that each
has squared Hilbert--Schmidt norm eight.
Since $\mathcal R$ is trace-free, we can subtract $w^2 I/4$ from
$\Psi\Psi^*$ without changing its pairing with $\mathcal R$.
The identity $\operatorname{tr}((\Psi\Psi^*)^2)=w^4\operatorname{tr}(M^2)$
gives
\[
 \|\Psi\Psi^*-w^2 I/4\|_{\mathrm{HS}}^2=w^4(\tr M^2-1/4).
\]
Applying the Cauchy--Schwarz inequality and using
$8(\tr M^2-1/4)=6P^2$, we obtain
\[
 |\langle\mathcal R\Psi,\Psi\rangle|\le
            \sqrt6 |F_A^-|w^2 P(M).
\]

Let $\Omega=\{w>0\}$ and $f=w^{2/3}$. We extend the product of $f$
with any bounded function of $M$ by zero outside $\Omega$.
We first show that
\begin{equation}\label{eq:tested}
 \int_\Omega\left(f^2+\tfrac12|df|^2+
       \tfrac12 f^2\int_{S^2}|dq_a|^2\,d\sigma\right)d\mu
 \le \tfrac{\sqrt6}{3}\int_{S^4}|F_A^-|f^2P\,d\mu .
\end{equation}
For $\varepsilon>0$, set $h_\varepsilon=(w^2+\varepsilon)^{-1/3}$.
We test \eqref{eq:lich} with $h_\varepsilon\Psi$ and sum over the
columns. Integration by parts gives
\[
 \int h_\varepsilon\left(
 |\nabla\Psi|^2-\tfrac23\frac{w^2}{w^2+\varepsilon}|dw|^2
              +3w^2\right)d\mu
       =-\int h_\varepsilon\langle\mathcal R\Psi,\Psi\rangle\,d\mu .
\]
Differentiating $w^2$ shows that the term involving $|dw|^2$
vanishes where $w=0$. By Lemma~\ref{lem:joint}, the integrand
on the left is nonnegative, so we can apply Fatou's lemma on
$\Omega$ as $\varepsilon\downarrow0$. On the right, we apply
the dominated convergence theorem since
$h_\varepsilon w^2\le w^{4/3}$. Dividing by three and using
$\tfrac29 w^{-2/3}|dw|^2=\tfrac12|df|^2$ on $\Omega$, we obtain
\eqref{eq:tested}.

For $\tau>0$, set $v_a=(f-\tau)_+q_a$, where $t_+=\max(t,0)$.
The extension of $v_a$ by zero is Lipschitz on $S^4$.
We apply Lemma~\ref{lem:sob} to $v_a$ and average over $a$.
By \eqref{eq:normq}, the mixed term in $\int|dv_a|^2\,d\sigma$
vanishes. Thus the left side of \eqref{eq:tested} bounds the average
of $\int_{S^4}(v_a^2+\tfrac12|dv_a|^2)\,d\mu$.
As $\tau\downarrow0$, monotone convergence gives
\begin{equation}\label{eq:upper}
 \int_{S^2}\|f^2q_a^2\|_{L^2(d\mu)}\,d\sigma(a)
                  \le \tfrac{\sqrt6}{3}\int_{S^4}|F_A^-|f^2P\,d\mu .
\end{equation}
To bound the left side of \eqref{eq:upper} from below, we average
 over $A_5$. For each $g\in A_5$, we have $f(gx)=f(x)$ and
$M(gx)=gM(x)g^{-1}$. Hence the integral of $f^4q_a^4$ over $S^4$
is unchanged when we replace $a$ by $ga$.
Writing $\|\cdot\|_2$ for the norm in $L^2(d\mu)$, we obtain
\[
\begin{aligned}
 \int\|f^2 q_a^2\|_2\,d\sigma
 &=\int\big\|f^2(\mathbb E_g q_{ga}^4)^{1/2}\big\|_2\,d\sigma\\
 &\ge\left\| f^2\int(\mathbb E_g q_{ga}^4)^{1/2}\,d\sigma\right\|_2
 \ge\sqrt2\,\|f^2P\|_2.
\end{aligned}
\]
The first inequality follows from the integral triangle inequality
and the second from Lemma~\ref{lem:orbit}.
Cauchy--Schwarz bounds the right side of \eqref{eq:upper} by
\[
 \frac{\sqrt6}{3}
 \left(\frac{4\pi^2\EE_-(A)}{8\pi^2/3}\right)^{1/2}
            \|f^2P\|_2=\sqrt{\EE_-(A)}\,\|f^2P\|_2 .
\]
Since $\Psi$ is nonzero and $P\ge1/3$, the norm $\|f^2P\|_2$ is positive.
Comparing the two bounds and cancelling this norm gives
$\EE_-(A)\ge2$, which proves the second assertion.

For a single nonzero spinor $\Psi$, put $w=|\Psi|$. At each point
where $w>0$, the test for $dw$ in \eqref{eq:gram} uses just one
unit column, $A_1=\Psi/w$. The Gram matrix is $3I_4/4$, so
$|\nabla\Psi|^2\ge(4/3)|dw|^2$. Since the endomorphism
$\Psi\Psi^*/w^2$ is a rank-one projection, the trace-free pairing
above gives $P=1$. With $q_a=1$, the same test and truncation give
\[
\|f^2\|_2\le\sqrt{\EE_-(A)}\,\|f^2\|_2.
\]
This proves the first assertion. Interchanging the two spin lines
proves both estimates for $D_A^+$.
\end{proof}

\section{The flow and the local indices}\label{sec:flow}

\subsection{A smooth limit away from finitely many points}
Fix a small $\eta>0$ as in Proposition~\ref{prop:trial} and take
$A_0=A_\eta$ as the initial connection. The energy gap
$\Delta=23-\EE(A_0)$ is then positive.

\begin{theorem}[{\cite[Corollary~1.2]{W19}}]\label{thm:exist}
Every classical solution of the Yang--Mills flow
$\partial_s A=-d_A^*F_A$ on a closed Riemannian four-manifold
extends smoothly for all positive time.
\end{theorem}

Struwe's local existence theorem \cite{Struwe} gives a short-time
solution $A(t)$ with smooth initial value $A_0$.
See also \cite[Appendix~A]{DW} for local well-posedness.
By Theorem~\ref{thm:exist}, $A(t)$ extends smoothly for all positive time.
Since $\partial_s F_A=d_A\partial_s A$, integration by parts gives
the energy identity
\begin{equation}\label{eq:flow}
 \EE(A(t))+\frac1{2\pi^2}\int_0^t\|\partial_s A\|_{L^2}^2\,ds
                    =\EE(A_0).
\end{equation}
Here the $L^2$ norm uses the Riemannian volume measure and the
quaternionic norm.

To prove uniqueness, let $A$ and $B$ be two smooth solutions on a
compact time interval and set $a=B-A$. We test the difference of
the two equations with $a$ and use $F_B-F_A=d_Aa+a\wedge a$ to obtain
\[
 \tfrac12\partial_s\|a\|_2^2
 =-\langle d_A a,d_Aa+a\wedge a\rangle_{L^2}
    +O(\|F_B\|_\infty\|a\|_2^2).
\]
The mixed term satisfies
\[
 |\langle d_Aa,a\wedge a\rangle_{L^2}|\le
 \tfrac12\|d_Aa\|_2^2+C\|a\|_\infty^2\|a\|_2^2.
\]
Since $\|F_B\|_\infty$ and $\|a\|_\infty$ are bounded on the interval,
we have $\tfrac12\partial_s\|a\|_2^2\le C\|a\|_2^2$.
If $A$ and $B$ have the same initial value, Gronwall's inequality
gives $a=0$. Each fixed lift transforms $A(s)$ into a solution with
the same initial value $A_0$. By uniqueness, each lift preserves $A(s)$.

See Hong and Tian \cite{HT} for the asymptotic behavior of the flow.
We use the following four-dimensional version of Waldron's
compactness theorem.

\begin{theorem}[{\cite[Theorems~1.1, 1.3 and Corollary~1.4]{W23}}]\label{thm:compact}
Let $A(t)$ be a smooth Yang--Mills flow on a closed four-manifold $M$,
and let $(t_i)$ be any sequence of times tending to infinity.
Then for some finite set $S\subset M$, a subsequence of $(A(t_i))$
converges to a smooth Yang--Mills connection on $M\setminus S$.
The convergence is smooth, modulo bundle identifications, on every
compact subset of $M\setminus S$.
\end{theorem}

We apply the cited results to the time translates $s\mapsto A(t_i+s)$
on a fixed interval. The curvature is uniformly bounded in $L^2$.
By \eqref{eq:flow}, the integral of the squared speed over this
interval tends to zero as $i\to\infty$. Theorem~1.1 of \cite{W23}
then implies that the exceptional set has locally finite
$\mathcal H^0$ measure. Since $\mathcal H^0$ is counting measure
and the sphere is compact, the exceptional set is finite.

To extend the limit across the exceptional points, we use
Uhlenbeck's theorem on isolated singularities. By conformal
invariance in dimension four, we may work on a punctured
Euclidean ball.

\begin{theorem}[{\cite[Theorem~4.1]{Uhl}}]\label{thm:remove}
A smooth Yang--Mills connection of finite energy over a punctured
four-ball extends, in a suitable gauge, to a smooth Yang--Mills
connection over the ball.
\end{theorem}

Choose a convergent subsequence $A_i=A(s_i)$ with $s_i\to\infty$.
Enlarge the exceptional set to its finite $G$-saturation $\Sigma$.
Exhausting $S^4\setminus\Sigma$ by compact sets, we see that the
energy of the limiting connection is at most $\EE(A_0)$.
By Theorem~\ref{thm:remove}, the limit extends across $\Sigma$ to
a smooth Yang--Mills connection $A'$ on a bundle $E'$ over $S^4$.
To determine $E'$, we shall study its equivariant index $R'=R(E')$
and its charge $k'=\dim R'$.

\subsection{The action on the limit}
Compactness gives $\SU(2)$ bundle isomorphisms $\Phi_i:E\to E'$
over an exhaustion of $S^4\setminus\Sigma$. These isomorphisms need
not preserve the given group action, so we transport the action to
$E'$ and pass to the limit. By taking finite intersections of
translates, we may assume that each set in the exhaustion is
invariant under the action on the base. For each
$\gamma\in\widetilde G$, let $g$ be the corresponding rotation of
the base. The map $\gamma_i=\Phi_i\gamma\Phi_i^{-1}$ covers $g$
and preserves the transported connection. Thus its matrix $u_i$ in
local frames satisfies
\[
      du_i=u_i a_i-(g^*a_i')u_i ,
\]
where $a_i,a_i'$ are the transported connection forms in the source
and target frames, respectively. In quaternionic unitary frames,
$u_i$ takes values in $\Sp(1)$ and is therefore uniformly bounded.
The equation then gives uniform bounds for $du_i$ on compact subsets.
Differentiating the equation successively gives uniform bounds for
all higher derivatives there. We can therefore choose a diagonal
subsequence along which $\gamma_i$ converges smoothly on compact
subsets to a map $\gamma'$ for every $\gamma\in\widetilde G$.
The limit maps $\gamma'$ satisfy the group laws and preserve $A'$.
The central element $-1$ still acts by $-1$.

In smooth frames for the extended connection $A'$, the same equation
bounds the first derivatives of the matrix of $\gamma'$ near each
puncture. Any two points in a punctured Euclidean ball of radius $r$
can be joined within it by a path of length at most $(2+\pi)r$.
It follows that the matrix has a unique limit at the puncture.
Parallel transport of this limit along radial segments extends
$\gamma'$ smoothly across the puncture.

On each invariant compact region of convergence, set
\[
 \widehat\Phi_i=\frac1{|\widetilde G|}
       \sum_{\gamma\in\widetilde G}\gamma'\Phi_i\gamma^{-1}.
\]
This average is an equivariant quaternionic linear map covering the identity.
In the transported frames, $\widehat\Phi_i\Phi_i^{-1}\to I$ smoothly,
so $\widehat\Phi_i$ is invertible for all sufficiently large $i$.
To restore the metric, replace $\widehat\Phi_i$ by
\[
 \widehat\Phi_i(\widehat\Phi_i^*\widehat\Phi_i)^{-1/2}.
\]
This replacement preserves equivariance and smooth convergence.

\subsection{Local charges}
Call a virtual representation $Z$ \emph{mixed} if neither $Z$
nor $-Z$ is genuine. Thus a mixed index forces a zero mode of
each chirality. The compactness result we need concerns the total
index at a point, even when concentration occurs at several scales.
It follows from excision and Theorem~\ref{thm:modes}.

\begin{proposition}\label{prop:loss}
Choose one representative $p$ from each exceptional orbit.
Let $G_p$ be the stabilizer of $p$ and set $m_p=[G:G_p]$.
There are virtual real $G_p$-modules $Z_p$ of dimension $b_p$
such that
\begin{equation}\label{eq:budget}
 R(E)=R'+\sum_p\operatorname{Ind}_{G_p}^G Z_p,\qquad
 1=k'+\sum_p m_p b_p,\qquad
 23>\mathcal E(A')+\sum_p m_p e_p .
\end{equation}
We may take $e_p=|b_p|$ if $Z_p$ or $-Z_p$ is genuine and
$e_p=|b_p|+2$ otherwise.
Each $Z_p$ comes from a bundle on a local four-sphere.
The fiber representations of this bundle at $p$ and $-p$
are $E_p$ and $E'_p$, respectively.
\end{proposition}

\begin{proof}
Choose disjoint round coordinate balls about the exceptional points.
In stereographic coordinates centered at each such point $p$,
consider the annulus of inner radius $r$ and outer radius $2r$.
Use the equivariant isomorphisms constructed above to identify $E$
with $E'$ on these annuli, and trivialize $E'$ in radial gauge.
In this frame, the stabilizer of $p$ acts on every fiber by the
same representation as on $E'_p$. The connection form of $A'$ is
$O(r)$, and its first derivatives are $O(1)$.

Choose a sequence of radii $r\downarrow0$. For each $r$, take $i$
large enough that the same estimates hold for the connection form
of $A_i$ on all the annuli simultaneously. Choose a radial cutoff
equal to one near the inner boundary and zero near the outer
boundary, with derivative $O(1/r)$. Multiplying the connection
form of $A_i$ by this cutoff costs $O(r^4)$ in energy on each
annulus.

For the local sphere at $p$, use the original oriented sphere as the
compactification of the coordinate space. Leave $A_i$ unchanged on
the inner ball and attach the trivial bundle with zero connection
form over the exterior. In the exterior frame, the action on the
fibers is constant. The fibers at $p$ and $-p$ are $E_p$ and $E'_p$,
respectively. By conformal invariance in dimension four, stereographic
projection preserves the curvature integrals. Denote the ordinary
charge and index of the resulting smooth invariant connection by
$b_p$ and $Z_p$, respectively.

To compare the indices, choose a radial frame for $A_i$ based at $p$
on the inner ball. The identification of $E$ with $E'$ on the
exterior is equivariant. On the annulus, the transition map from
the inner frame to the radial frame of $E'$ is precisely the map
used to cap the local bundle. Radial retraction gives an equivariant
homotopy from this map to its restriction to a concentric sphere.
The restriction is a clutching map of the form used in
Section~\ref{sec:insert}. Thus \eqref{eq:exc} gives the stated
formula for $R(E)-R'$. Since this identity depends only on the
bundles, changing the connection on the annuli does not affect it.
Taking dimensions gives the charge identity.

In the units of \eqref{eq:energy}, the local curvature integral is at
least $|b_p|$. If $Z_p$ is mixed, Theorem~\ref{thm:modes} gives
$\EE_+\ge1$ and $\EE_-\ge1$ for the capped connection.
In this case, \eqref{eq:split} raises the lower bound to $|b_p|+2$.
For fixed $r$, the energy of $A_i$ outside the balls of radius $2r$
converges to that of $A'$ on the same region as $i\to\infty$.
The energy of $A'$ inside these balls tends to zero as $r\to0$.
Thus we can first choose $r$ small and then $i$ large so that the
annular errors, the omitted energy of $A'$, and the exterior
convergence error sum to less than $\Delta/2$.
For this single pair $(r,i)$, we have
\[
       \EE(A')+\sum_p m_p e_p
            \le \EE(A_i)+\Delta/2\le23-\Delta/2.
\]
Fix the local indices for this pair. This proves \eqref{eq:budget}
without requiring an energy identity for the individual bubbles.
\end{proof}

\section{Possible losses of charge}\label{sec:loss}

\subsection{Small orbits}
An orbit with $Z_p=0$ may be ignored in \eqref{eq:budget}, even if it carries
curvature. Suppose $Z_p\ne 0$. If $b_p\ne 0$, the triangle inequality shows
that the total cost, including the other charges, is at least
$m_p |b_p|+|1-m_p b_p|$. For a mixed index of dimension zero, the total
cost is at least $2m_p+1$. Thus we need to consider only orbits of size
at most eleven.

There are just two such orbits. One consists of the poles $q$ and
$-q$, the other of the ten vertices $(\pm v_i,0)$. To obtain $v_i$,
project the $i$th standard basis vector of $\R^5$ onto $H$ and
normalize the projection to have length one.
A nonconstant five-tuple $x$ has at least twenty distinct permutations
unless its entries have multiplicities $(4,1)$ or $(3,2)$. There are
five distinct permutations in the first case and ten in the second.
In neither case is $-x$ a permutation of $x$, so the action of $T$
at least doubles each count. In the $(4,1)$ case, a transposition
of two equal entries fixes $x$ and changes the sign of $t$. Thus
the orbit can have ten points only if $t=0$. The stabilizer of each
vertex is the copy of $S_4$ that fixes the corresponding letter and
has trivial $T$ coordinate.

\subsection{The character at a pole}
Let $Z$ be the index of the local sphere at $q$. If there is no such
sphere, set $Z=0$. Write $\ell=\dim Z$ and let $\chi$ denote the
ordinary trace after complexification. We claim that
\begin{equation}\label{eq:pole}
 \ell\equiv 0\ \text{or}\ 1\pmod5,\qquad
 \chi_Z(g)=\ell\bmod 5\quad(g\text{ a five-cycle}),\qquad
 \chi_Z(T)=\ell\bmod 2 ,
\end{equation}
where we take the least nonnegative residues.
To compute $\chi_Z$, we use the Lefschetz formula of Atiyah and Bott
\cite{AB1}. We recall the formula for isolated fixed points to specify
the denominator.

\begin{theorem}[{\cite[Theorem~A]{AB2}}]\label{thm:AB}
Let $h$ be an isometry of a closed manifold equipped with an elliptic
complex of bundles $C^j$. Suppose that $h$ acts by bundle maps that
preserve the complex. If every fixed point of $h$ is nondegenerate,
then the alternating trace of $h$ on the cohomology of the complex is
\[
     \sum_{x:\,hx=x}
       \frac{\sum_j(-1)^j\tr(h\mid C_x^j)}
            {|\det(I-dh_x)|}.
\]
\end{theorem}

Let $h\in J$ have no nonzero fixed vector in the tangent
representation $\delta H$. Then the only fixed points of $h$ on
the local sphere are $q$ and $-q$. Choose a lift $\tilde h$ of $h$
and apply Theorem~\ref{thm:AB} to the complexification of
\eqref{eq:dirac}. The spin characters are real, so dualization
leaves them unchanged. At $q$ set
\[
       a(h)=\tr(\tilde h\mid U_-)-\tr(\tilde h\mid U_+).
\]
The alternating fiber trace at $q$ is $a(h)$ times the trace
of $\tilde h$ on the twisting fiber. At $-q$ the spin lines
exchange places, so the corresponding factor is $-a(h)$.
Let $\alpha$ and $\beta$ be the two rotation angles of $h$ on
$\delta H$. The half-angle formulas give
\[
 a(h)^2=16\sin^2(\alpha/2)\sin^2(\beta/2)
          =\det(I-h\mid\delta H).
\]
The determinant is nonzero by hypothesis, so we can cancel a
factor of $a(h)$ in the fixed point formula to obtain
\begin{equation}\label{eq:fp}
 \chi_Z(h)=
 \frac{\operatorname{tr}(\tilde h|E_q)
       -\operatorname{tr}(\tilde h|E'_q)}
      {\operatorname{tr}(\tilde h|U_-)
       -\operatorname{tr}(\tilde h|U_+)} .
\end{equation}
All traces here are complex. Changing the lift reverses the
signs of both the numerator and the denominator. For $T$ we have
$a(T)=-4$ and $\det(I-T\mid\delta H)=16$. If $h$ is a five-cycle,
then $a(h)=\pm\sqrt5$ and $\det(I-h\mid\delta H)=5$.
If $q\notin\Sigma$, smooth equivariant convergence near $q$
identifies the fibers $E_q$ and $E'_q$, so \eqref{eq:fp} holds
with $Z=0$.

By \eqref{eq:fibers}, the original fiber at $q$ is $U_-$. On $E'_q$ the lift
of $T$ squares to the identity and hence acts by $1$ or $-1$. Thus
$\chi_Z(T)$ is either $0$ or $1$. Since $\ell-\chi_Z(T)$ is twice
the virtual dimension of the negative $T$-eigenspace, $\chi_Z(T)$
has the same parity as $\ell$.
Consider two distinct double transpositions on the first four letters.
They commute and act on the three-dimensional sum-zero space of
these letters as half-turns about orthogonal axes. The corresponding
Clifford products therefore anticommute, so the lifts have commutator
$-1$. This commutator still acts as $-1$ on $E'_q$. Thus the
projective action of $A_5$ on $E'_q$ is nontrivial and hence faithful
by the simplicity of $A_5$.

A lift of a five-cycle acts on $E'_q$ with projective order
five. Its fifth power acts by the same scalar on $E'_q$ and
on both spin lines. The eigenvalues of the lift on $E'_q$ are
fifth roots of this scalar and are reciprocals of each other.
The projective order rules out central pairs, leaving exactly
two possible traces. These are the two distinct traces on
$U_\pm$ given in Section~\ref{sec:spin}. Hence \eqref{eq:fp} is zero or one.
If an element of order five has integer trace on a module, then
its trace differs from the dimension of the module by a multiple
of five. This also holds for virtual modules. Indeed, the fifth
cyclotomic polynomial implies that the four nontrivial fifth roots
of unity have equal virtual multiplicities. This proves
\eqref{eq:pole}.

First, $Z$ must be mixed whenever $\ell\in\{5,-5,-4\}$. By the
character calculation in Section~\ref{sec:spin}, the $A_5$-modules
$\mathbf1,L_+,L_-,H,Y$ are irreducible and pairwise inequivalent.
Their squared dimensions sum to $1+9+9+16+25=60=|A_5|$, so the
list is complete.

Suppose that $Z$ is not mixed. Then either $Z$ or $-Z$ is a genuine
representation of dimension $|\ell|$. If $\ell=\pm5$, the two
$T$-eigenspaces of this representation have dimensions two and three.
On the two-dimensional eigenspace, $A_5$ acts trivially, so a
five-cycle has trace $2$. On the three-dimensional eigenspace,
its trace is $3$ if the action is trivial and $\phi$ or $\psi$
otherwise. These traces cannot sum to zero as required by
\eqref{eq:pole}.

If $\ell=-4$, both $T$-eigenspaces of $-Z$ have dimension two,
so $A_5$ acts trivially on both. A five-cycle therefore has trace
$4$ on $-Z$, contradicting the required value $-1$.

Second, if $\ell=-4$ and there is no vertex index, the residual
index $R'=L-Y-\operatorname{Ind}_J^G Z$ cannot be genuine.
Suppose it were. The negative $T$-eigenspace of $Z$ has virtual
dimension $-2$, so the negative $T$-eigenspace of $R'$ has
dimension four. Since only the term induced from $J$ contributes
to this eigenspace, it is isomorphic to its sign twist.

To identify this eigenspace as an $S_5$-module, consider
$\mathbf1,H,Y$, their sign twists, and $L$.
The first six are irreducible since their restrictions to $A_5$
are irreducible. The traces of a transposition on $\mathbf1,H,Y$
are $1,2,1$, respectively, so each is distinct from its sign twist.
Odd permutations exchange the two inequivalent irreducible summands
of $L|_{A_5}$, so $L$ is irreducible as an $S_5$-module.
The squares of the dimensions of these seven representations sum
to $120$, so the list is complete.

Tensoring with $\epsilon$ exchanges the members of each pair.
They must therefore occur with equal multiplicities in the negative
$T$-eigenspace of $R'$. In dimension four, the only possibility
is $2(\mathbf1+\epsilon)$.
By \eqref{eq:pole} and induction, a five-cycle has trace $1-2=-1$
on $R'$. Since a five-cycle is even, it acts as the identity on
$2(\mathbf1+\epsilon)$. The remaining five eigenvalues must
therefore sum to $-5$. Each has absolute value one, so all five
must equal $-1$. This is impossible for an element of order five.

\subsection{The remaining cases}
Let $V$ be the local index at a vertex, with $V=0$ if the vertex
term in \eqref{eq:budget} is absent. Write $b=\dim V$.
The contribution of the ten vertices to the index is induced from
the virtual $S_4$-module $V$ and is given by
\begin{equation}\label{eq:vertex}
 (1+\delta)\operatorname{Ind}_{S_4}^{S_5}V .
\end{equation}
Here $1$ denotes the trivial line in the representation ring.
In every case, $b$ and $\ell$ must satisfy
\begin{equation}\label{eq:base}
 10|b|+2|\ell|+|1-10b-2\ell|<23
\end{equation}
This inequality rules out $|b|\ge2$.
If $b=\pm1$, then $V$ cannot be mixed, since the ten vertices
alone would contribute $30$ to the lower bound for the energy.
Thus $V$ is a line or the negative of a line. By the permutation
action of $S_5$ on five letters, $\operatorname{Ind}_{S_4}^{S_5}V$
is, up to sign, $\mathbf1+H$ or $\epsilon(\mathbf1+H)$.

A mixed pole index $Z$ raises the lower bound in \eqref{eq:base}
by four, two for each pole. A mixed residual index raises it by two.
For each $b$, we first use \eqref{eq:base} to bound $\ell$ and then
apply \eqref{eq:pole}. The last column also takes into account the
extra four when $\ell\in\{-5,-4,5\}$, since $Z$ must then be mixed.
\[
\begin{array}{c|c|c|c}
 b&\text{range from \eqref{eq:base}}&
 \ell\ \text{after \eqref{eq:pole}}& \ell\ \text{after the extra cost}\\ \hline
 -1&0\le\ell\le5&0,1,5&0,1\\
  0&-5\le\ell\le5&-5,-4,0,1,5&-4,0,1\\
  1&-5\le\ell\le0&-5,-4,0&0
\end{array}
\]
For example, if $b=0$, then $2|\ell|+|1-2\ell|$ equals
$1-4\ell$ for $\ell\le0$ and $4\ell-1$ for $\ell\ge1$.
At $\ell=6$ this expression equals $23$, so the strict inequality fails.
In this row we must still distinguish $V=0$ from a nonzero virtual
module of dimension zero.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose for contradiction that $|k'|\ne1$ or that the smooth limit $A'$
is an instanton. We consider the four possibilities for $V$.

\emph{1. No vertex index.}
Here $b=0$, so the last column of the table leaves only $\ell=-4,0,1$.

If $\ell=-4$, each pole costs at least six. We have shown that
$R'$ cannot be genuine in this case. Since $\dim R'=9$, it must
be mixed. Thus
\[
        \EE(A')+2e_q\ \ge\ (9+2)+2(4+2)=23,
\]
contrary to \eqref{eq:budget}.

If $\ell=0$ or $\ell=1$, then $|k'|=1$. By our assumption, $A'$
would have to be an instanton. Its index $R'$ would then be a
line or its negative. Every real line character restricts to
either the trivial character or the sign character on $S_5$.
Since transpositions and four-cycles are both odd, $R'$ would
have the same trace on both classes.

The induced pole term has trace zero on odd permutations, so
$R'$ and $L-Y$ have the same character on these two classes.
The formula $\chi_L(g)=(\chi_H(g)^2-\chi_H(g^2))/2$ gives zero
on both classes. A transposition fixes four pairs and three letters,
whereas a four-cycle fixes no pairs and one letter. Thus
$\chi_Y$ takes the values $1$ and $-1$, respectively.
It follows that $R'$ has trace $-1$ on transpositions and $1$
on four-cycles, a contradiction.

\emph{2. A nonzero vertex index of dimension zero.}
The ten vertices together cost at least twenty. Since the residual
charge $k'$ is odd, $\EE(A')\ge1$. If $\ell\ne0$, the two poles
would cost at least two more. If $\ell=0$ and $Z\ne0$, then $Z$
would be mixed and the poles would cost at least four more.
Thus \eqref{eq:budget} forces $Z=0$.

It follows that $k'=1$, so under our assumption $A'$ would be an
instanton and $R'$ would be genuine. By \eqref{eq:vertex}, the
negative $T$-eigenspace of $R'$ has dimension zero and hence vanishes.
Since $T$ acts trivially on $L-Y$, the negative $T$-eigenspace of
the induced vertex term must also vanish. The two $T$-eigenspaces
in \eqref{eq:vertex} represent the same virtual $S_5$-module, so
the entire vertex term vanishes. This gives $R'=L-Y$, which is
mixed, a contradiction.

\emph{3. Positive vertex dimension.}
Here $b=1$ and $k'=-9-2\ell$. Inequality \eqref{eq:base} gives
$-5\le\ell\le0$, and \eqref{eq:pole} leaves only $-5,-4,0$.
For either negative value, the mixed pole indices add four to the
lower bound in \eqref{eq:base}, contradicting \eqref{eq:budget}.
Thus $\ell=0$ and $k'=-9$. Even in this case, a mixed pole index
would give a lower bound of $10+4+9=23$.
Hence $Z=0$ and $\mathcal E(A')<13$.

By \eqref{eq:vertex}, the coefficient of $L$ in $R'$ is one.
Since $R'$ is the formal difference of the two Dirac kernels,
$\ker D^+_{A'}$ contains a copy of $L$. On restriction to $A_5$,
this copy splits as $L_++L_-$. Either irreducible three-dimensional
summand gives $\mathcal E_+(A')\ge2$ by Theorem~\ref{thm:modes}.
Thus $\mathcal E(A')\ge 9+4=13$, contradicting $\mathcal E(A')<13$.

\emph{4. Negative vertex dimension.}
Here $b=-1$ and $k'=11-2\ell$. By \eqref{eq:base}, we have
$0\le\ell\le5$. The mixed pole bound rules out $\ell=5$.
For both remaining values, $\ell=0$ and $\ell=1$, the lower bound
in \eqref{eq:base} is $21$, so $Z$ cannot be mixed.
Thus $Z$ is either zero or a genuine line on which $A_5$ acts trivially.

The module induced from $Z$ has dimension at most two.
Since $Y|_{A_5}$ is irreducible of dimension five, this module cannot contain $Y$.
Together with \eqref{eq:vertex}, this shows that the coefficient of $Y$ in $R'$ is $-1$.
Hence $\ker D^-_{A'}\ne0$, and Theorem~\ref{thm:modes} gives
$\mathcal E_-(A')\ge1$. Adding the contributions from the vertices,
the poles and $A'$ gives a lower bound of
$10+2\ell+(11-2\ell)+2=23$, contrary to \eqref{eq:budget}.

Each case leads to a contradiction. Thus $|k'|=1$ and both
parts of $F_{A'}$ are nonzero. By \eqref{eq:budget}, we have
$\EE(A')<23$. If necessary, we pull back $A'$ by a reflection
to obtain a connection with second Chern number one.
\end{proof}

\begin{remark}
The proof does not rule out concentration. For instance, if $V=0$
and $\ell=1$, the limiting charge would be $-1$. The comparison of
traces on transpositions and four-cycles in Case~1 shows that $A'$
could not be an instanton. Thus we need not assert convergence on
the original bundle.
\end{remark}

\appendix
\section{A polynomial inequality on the triangle}\label{sec:cert}

We keep the notation $m,D,r,J_0,K_0$ from \eqref{eq:Kzero} and the
column vector $\lambda=(m_1,m_2,m_3,0,0,0)^t$. To complete the proof
of Lemma~\ref{lem:joint}, it remains to show that
\begin{equation}\label{eq:spectral}
 \lambda_{\max}(N^{1/2}K_0N^{1/2})<1
 \quad\text{if}\quad m_i\ge0,\quad m_1+m_2+m_3=1 .
\end{equation}
At the center of the triangle, $K_0\lambda=0$. On the lines of
constant vectors, the first diagonal block of $K_0$ has eigenvalue
$0$ and the second has eigenvalue $4/3$. On the sum-zero subspaces,
the two blocks act by the scalars $1$ and $5/6$, respectively.
Since $J_0^tJ_0=3I-\one\one^t$ with $\one=(1,1,1)^t$, both
singular values of the off-diagonal block on these subspaces are
$1/\sqrt6$. The larger eigenvalue of the corresponding matrix
$\left(\begin{smallmatrix}1&1/\sqrt6\\1/\sqrt6&5/6\end{smallmatrix}\right)$
is $4/3$. Thus at the center the left side of \eqref{eq:spectral}
is $3(.429)^2<1$.
The largest eigenvalue in \eqref{eq:spectral} varies continuously
along each segment from the center to a point of the triangle.
If it reached $1$ anywhere on the segment, we would have
\[
 \det(I-K_0N)=\det(I-N^{1/2}K_0N^{1/2})=0
\]
at that point. It therefore suffices to show that $\det(I-K_0N)$
never vanishes on the triangle.

In the interior of the triangle, let $S_0$ be the diagonal matrix with entries
$1,1,1,\sqrt{2r_1},\sqrt{2r_2},\sqrt{2r_3}$. Then $S_0$ commutes with $N$.
Conjugating $K_0$ by $S_0$ removes the square roots and gives
\[
 K=S_0K_0S_0^{-1}
   =\begin{pmatrix}
    3(D-mm^t)&J_0/2\\
    \diag(r)J_0^t&(3I_3-4D+\one m^t)/2
    \end{pmatrix}.
\]
Put $m=(x,y,1-x-y)^t$ and let $s,c,d$ be as in \eqref{eq:M}.
Set $a_0=104/1000$ and $b=4a_0c+4a_0^2s+c^4$. Define the polynomial
\begin{equation}\label{eq:det}
 F(x,y)=\det\begin{pmatrix}
 I_6-\frac94 c^2K&K\lambda\\[2pt]
 \frac{27}{8}b\lambda^t&d
 \end{pmatrix}=d\det(I-K_0N).
\end{equation}
To obtain the last equality, use $d$ to clear the entries above it in the last column.
By continuity, the equality holds up to the boundary.
Since $d>0$ on the closed triangle, it suffices to prove that $F(x,y)>0$ there.

We use the elementary coefficient bound in the Bernstein basis on
a simplex. See, for instance, \cite[pp.~1331--1332]{Leroy} for this
basis and more general bounds. We include the calculation for
\eqref{eq:det} so that the reader can verify both the degree and the
strict margin.

The polynomial $F$ has total degree $25$. Write
$F=\sum f_{ij}x^iy^j$ and set $z=1-x-y$. To express $F$ in the
Bernstein basis of degree $45$, multiply each monomial $x^iy^j$
by $(x+y+z)^{45-i-j}=1$. For nonnegative integers $p,q$ with
$p+q\le45$, the coefficient of
$\binom{45}{p}\binom{45-p}{q}x^p y^q z^{45-p-q}$ is
\begin{equation}\label{eq:bern}
       B_{pq}=\sum_{i\le p,\,j\le q} f_{ij}
             \frac{(p)_i(q)_j}{(45)_{i+j}},
       \qquad (v)_i=v(v-1)\cdots(v-i+1),\quad(v)_0=1 .
\end{equation}
Since the basis functions are nonnegative and sum to one,
$F\ge\min_{p+q\le45}B_{pq}$. We evaluate all
$\binom{47}{2}=1081$ coefficients exactly and find
\[
 \min_{p+q\le45} B_{pq}
 =\frac{69077901845283478142286907125931191}
        {218132464000000000000000000000000000000}
 >\frac3{10000}.
\]
The minimum occurs when $(p,q,45-p-q)$ is any of the six
permutations of $(0,9,36)$. Thus $F>0$, which proves
\eqref{eq:spectral}.

The PARI/GP code below verifies the calculation using only integer
and rational arithmetic. After homogenizing $F$ to degree $45$, we
set $z=1$, since the exponents of $x$ and $y$ in each term determine
the exponent of $z$. In the code, the tilde denotes transposition
and the column vector $L$ represents $\lambda$.

\smallskip
\noindent\begin{minipage}{\linewidth}
\small
\begin{verbatim}
default(parisize,64000000);
m=[x,y,1-x-y]~; D=matdiagonal(m); L=concat(m,[0,0,0]~);
s=(3*(m~*m)-1)/2; c=(429+104*s)/1000; d=1-s*c^2;
a=104/1000; b=4*a*c+4*a^2*s+c^4;
J=[0,-1,1;1,0,-1;-1,1,0]; r=[m[2]*m[3],m[3]*m[1],m[1]*m[2]];
V=(3*matid(3)-4*D+matrix(3,3,i,j,m[j]))/2;
K=matconcat([3*(D-m*m~),J/2;matdiagonal(r)*J~,V]);
F=matdet(matconcat([matid(6)-9*c^2*K/4,K*L;27*b*L~/8,d]));
{
my(H=0,t=0,u=1,n=0,P=List());
for(i=0,poldegree(F,x),
  my(f=polcoef(F,i,x));
  if(f!=0,
    t=max(t,i+poldegree(f,y));
    for(j=0,poldegree(f,y),
      H+=polcoef(f,j,y)*x^i*y^j*(1+x+y)^(45-i-j))));
if(t!=25,error("degree"));
for(p=0,45,
  for(q=0,45-p,
    my(v=polcoef(polcoef(H,p,x),q,y)/(binomial(45,p)*binomial(45-p,q)));
    if(v<=3/10000,error("bound"));
    if(v<u,u=v; P=List());
    if(v==u,listput(P,[p,q,45-p-q])); n++));
print(t," ",n," ",u," ",Vec(P));
}
\end{verbatim}
\end{minipage}
\smallskip

For an independent check, we can use multilinearity to expand the
determinant in \eqref{eq:det} as
\[
 d\det B-\frac{27b}{8}\sum_{j=1}^3m_j\det B[j\leftarrow K\lambda],
              \qquad B=I_6-\tfrac94c^2K,
\]
where $B[j\leftarrow K\lambda]$ denotes $B$ with its $j$th column
replaced by $K\lambda$. Any term with two or more replaced columns
vanishes because those columns are identical. The supplementary
file \texttt{check93.py} uses this expansion and the falling factorials
in \eqref{eq:bern}.

The two computations differ in how they evaluate the determinant
and perform the change of basis. In the second computation, we clear
denominators by multiplying each column of $B$ by $8\cdot10^6$.
With $\widehat B=8\cdot10^6 B$, $\widehat K=2K$,
$\widehat d=10^6d$ and $\widehat b=10^{12}b$, we obtain the
following polynomial identity with integer coefficients
\[
\begin{aligned}
 2\cdot10^6(8\cdot10^6)^6 F
    &=2\widehat d\det\widehat B\\
    &\quad-27\widehat b\sum_{j=1}^3 m_j
               \det\widehat B[j\leftarrow\widehat K\lambda].
\end{aligned}
\]
In each determinant in the sum, the replacement column contributes
a factor of $2$, and the other five columns together contribute
$(8\cdot10^6)^5$. We compute these determinants using only
polynomial addition and multiplication. Let $C$ be a $6\times6$
matrix over the integer polynomial ring. For each set $I$ of row
indices, let $D_I$ denote the minor of $C$ formed from the rows
in $I$ and the first $|I|$ columns. Set $D_\varnothing=1$.
For $|I|=h\geq 1$, expanding $D_I$ along its last column gives
\[
  D_{\{i_1,\ldots,i_h\}}
    =\sum_{j=1}^h(-1)^{h+j} C_{i_j,h}
                 D_{\{i_1,\ldots,i_h\}\setminus\{i_j\}},
        \qquad i_1<\cdots<i_h .
\]
We divide the integer coefficients on the right-hand side of the
polynomial identity by $2\cdot10^6(8\cdot10^6)^6$ to recover the
coefficients of $F$. Applying \eqref{eq:bern} then gives the same
minimum as in the first computation.

\medskip
\noindent\textbf{Acknowledgments.}
Xueyuan Wan was supported by the National Key R\&D Program of China (Grant No.~2024YFA1013200) and the National Natural Science Foundation of China (Grant No.~12671100). The author used ChatGPT as auxiliary tools in this work.
The author completed and verified all mathematical arguments and
takes full responsibility for the content of this paper.

\end{document}